\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Interval Cuts of the Luce Positroid Along a Temperature Path},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ein}{\operatorname{Ein}}
\newcommand{\med}{\operatorname{med}}
\newcommand{\first}{\mathrm{first}}
\newcommand{\last}{\mathrm{last}}
\DeclareMathOperator{\Var}{Var}

\title[Interval cuts of the Luce positroid]{Interval Cuts of the Luce Positroid\\ Along a Temperature Path}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
A Luce permutation, read as a decorated permutation, indexes a positroid.
This note asks how close that positroid comes to splitting along a cyclic
interval $I$ of its ground set, as measured by the matroid connectivity
$\lambda(I)=r(I)+r(I^c)-k$. For every positroid and every cyclic interval,
$\lambda(I)$ equals the number of labels of $I$ that the decorated
permutation sends out of $I$. Along the temperature path, where label $i$
has rate $e^{\beta a(i)}$, these crossing counts divided by $n$ converge at
fixed $\beta$, uniformly over intervals, to masses of the Luce permuton, and
the best balanced interval cut converges to a variational value
$\Phi_\eps(\beta)$, which starts at $1/2$. For large $\beta$ it decays like
$2c_*/\beta$ when the fast labels come first, where
$c_*=E_1(e^{-\gamma})\approx0.4915$, and like $2\,\E|Z-\med Z|/\beta$ when
they come last, where $Z$ is the centred logarithm of a standard exponential
variable; in the second case the best interval is shifted off centre by
$\med Z/(2\beta)$. With fast labels first at $\beta=dn$, as $d\to0$ with
$dj,d(n-j)\to\infty$, the count at the prefix cut after $j$ is about $c_*/d$, with normal fluctuations whose
variance is about $0.369$ times the mean, a constant in closed form. The
scaled count $d\,c([1,j])$ satisfies a large deviation principle at speed $1/d$ whose rate
function at zero is the clean-cut exponent: a cut with no crossing is much
rarer than a Poisson count with the same mean would suggest. For the
loopless necklace polynomial matrix at distinct real nodes, each prefix crossing doubles the
minimal bond dimension for maximal minors. We give local transfers
attaining these dimensions, and sample a basis with probability
proportional to its squared minor in $O(\sum_{i=1}^n(1+c_{i-1}+c_i)^2)$
field operations, where $c_i$ counts labels leaving the first $i$ sites;
with the fast labels first, fixed points taken as coloops and $\beta/n$
fixed and positive, the expected cost is $O(n)$. For increasing nodes a second algorithm
allows arbitrary pinned sites and uses subtraction-free weights within the
same quadratic bound, given local gate weights.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\theta_1,\dots,\theta_n>0$ and let $T_1,\dots,T_n$ be independent with
$T_i\sim\Exp(\theta_i)$. Put $\sigma(i)=1+\#\{j:T_j<T_i\}$, the finishing
position of label $i$; its inverse, the finishing order, has the
Plackett--Luce law~\cite{Luce,Plackett}. Fix $\beta\ge0$ and set
$\theta_i=e^{\beta a(i)}$, with the two monotone arrangements
\[
\text{fast labels first: } a(i)=1-i/n,\qquad
\text{fast labels last: } a(i)=i/n .
\]
At $\beta=0$ the permutation is uniform; as $\beta$ grows it freezes, to the
identity or to the reversal. This one-parameter family is the
\emph{temperature path} of the companion notes: its cycles break up at
$\beta\asymp\sqrt n$~\cite{Cycles,Window}, its distance from uniformity and its
excedances are treated in~\cite{TV}, and the components of its positroid
in~\cite{Components}.

\subsection{How close is the positroid to splitting?}
Read as a decorated permutation, with each fixed point decorated as a loop
or a coloop, $\sigma$ indexes a positroid $M_\sigma$ on the ground set
$[n]$, placed around a circle~\cite{Postnikov}. The positroid splits as a
direct sum along a cyclic interval $I$ exactly when $\sigma(I)=I$
\cite[Corollary~7.9]{ARW}, and the companion note on positroid
components~\cite{Components} finds the scale of $\beta$ at which such splittings
break up the positroid. This note measures how far the positroid is from
splitting along an interval when it does not split. The natural measure is
the connectivity function of the matroid~\cite{Oxley},
\[
\lambda(I)=r(I)+r(I^c)-k,
\]
where $r$ is the rank function and $k$ the rank. It vanishes exactly at a
separator and is otherwise a positive integer.

The first result (Theorem~\ref{thm:identity}) identifies it. For every
decorated permutation $\pi$ and every cyclic interval $I$,
\[
\lambda(I)=c(I):=\#\{i\in I:\pi(i)\notin I\},
\]
the number of labels of $I$ that $\pi$ sends out of $I$. In a reduced plabic
graph with trip permutation $\pi$, exactly $c(I)$ strands run from the
boundary arc of $I$ to the boundary arc of $I^c$, and as many run back
(Corollary~\ref{cor:plabic}). So the question becomes one about crossing
counts of a random permutation, and the rest of the note treats it as such.

\subsection{Interval conductance}
For $0<\eps\le1/2$ put
\begin{equation}\label{eq:phi}
\varphi_\eps(\sigma)=\min\Bigl\{\frac{c(I)}{\min(|I|,n-|I|)}:
I\text{ a cyclic interval},\ \min(|I|,n-|I|)\ge\lfloor\eps n\rfloor\Bigr\},
\end{equation}
the smallest connectivity per label over intervals that are not too
short. By Theorem~\ref{thm:identity} it is a conductance of the positroid,
restricted to interval cuts. At $\beta=0$ it is close to $1/2$, and it
vanishes exactly when $\sigma$ preserves a cyclic interval $I$ with
$\min(|I|,n-|I|)\ge\lfloor\eps n\rfloor$. (The floor keeps the half interval
feasible at $\eps=1/2$ for odd $n$.)

At fixed $\beta$, the Luce permutation has a permuton limit $\mu_\beta$, due
to Borga, Chatterjee and Diaconis~\cite{BCD}. Theorem~\ref{thm:uniform}
shows that $c(I)/n$ converges to $\mu_\beta(I\times I^c)$ uniformly over
cyclic intervals, for both arrangements, and Theorem~\ref{thm:variational}
that $\varphi_\eps\to\Phi_\eps(\beta)$, the value of a variational problem
over intervals of the circle, with $\Phi_\eps(0)=1/2$. The values are
computed in Table~\ref{tab:phi} and Figure~\ref{fig:phi}. For large $\beta$
(Theorem~\ref{thm:large}),
\[
\beta\,\Phi^\first_\eps(\beta)\to2c_*,\qquad
\beta\,\Phi^\last_\eps(\beta)\to2\,\E|Z-\med Z|,
\]
where $Z=\log E+\gamma$ for a standard exponential $E$, so that $-Z$ is a
standard Gumbel variable shifted to mean zero, $\gamma$ is Euler's constant,
and $c_*=\E Z^+=E_1(e^{-\gamma})$ (Proposition~\ref{prop:cstar}). With the
fast labels last the symmetric interval $[1/4,3/4]$ is not optimal: shifting
it by $\med Z/(2\beta)$ balances the skewed noise, and the constant drops from
$4c_*$ to $2\,\E|Z-\med Z|$.

With fast labels first at $\beta=dn$, the number of labels crossing the cut after $j$ is
concentrated at $c_*/d$: $d\,c([1,j])\to c_*$ in $L^2$ as $d\to0$ once $dj$ and
$d(n-j)$ tend to infinity (Theorem~\ref{thm:count}). Its variance is asymptotically $0.3693\ldots$ times its mean, a constant in closed form, and its fluctuations are
normal on the scale $d^{-1/2}$ (Theorem~\ref{thm:var}). Section~\ref{sec:clean} compares this count with
the probability of a clean cut, the event that no label crosses, which the
components note~\cite{Components} computes, and gives a large deviation principle for the scaled count $d\,c([1,j])$ at speed $1/d$
(Theorem~\ref{thm:ldp}) whose rate function has curvature $1/V$ at $c_*$ and value $\kappa$ at $0$.

Section~\ref{sec:transfer} reads the crossings computationally. For a
loopless necklace use the polynomial matrix at distinct real nodes. It
realizes the positroid at increasing nodes and has its interval ranks at all
distinct nodes. At a prefix cut with $c$ crossings the
column spans of the two sides meet in a space of dimension $c$, and the
exterior algebra of that space carries the signed maximal minors across the
cut with bond dimension $2^c$, the least possible
(Theorem~\ref{thm:transfer}). To sample a basis with probability
proportional to its squared minor, a backward recursion with a Gram matrix
of order $c$ suffices (Theorem~\ref{thm:sample}), and updating the selected
subspace directly makes the work at a site quadratic in the adjacent widths
(Theorem~\ref{thm:quadratic}). A cut with $c$ crossings forces at least
$c^2$ inversions across it, so with fast labels first, fixed points
decorated as coloops and $\beta/n$ fixed and positive, the expected total
work is $O(n)$ (Corollary~\ref{cor:work}),
with no estimate of the widest cut. Section~\ref{sec:positive} gives a
subtraction-free variant at increasing nodes that allows arbitrary pinned
sites.

\subsection{Relation to the companion notes}
The components note~\cite{Components} studies the event $\lambda(I)=0$,
through the clean-cut probability $p(d)$ and its constant
$\kappa=\lim_{d\downarrow0}-d\log p(d)\approx1.1524$, found by Cristali et
al.~\cite{Cristali} for a related model. Theorem~\ref{thm:identity} is the
quantitative form of the splitting lemma used there~\cite[Lemma~2.2]{Components}. The excedance
note~\cite{TV} studies the displacement $\sigma(i)-i$ at $\beta=dn$, and its
description of the displacement is the input to Theorem~\ref{thm:count}(a). It also records, in~\cite[Remark~3.3]{TV}, the function $F_\beta$ of the
permuton used in Section~\ref{sec:permuton}.

\section{Connectivity and crossings}\label{sec:identity}

Let $\pi$ be a decorated permutation of $[n]$ and $M_\pi$ its positroid, of
rank $k$, with rank function $r$. A \emph{cyclic interval} is a nonempty
proper subset of $[n]$ of consecutive points of the circle. For a cyclic
interval $I$ put
\[
\lambda(I)=r(I)+r(I^c)-k,\qquad c(I)=\#\{i\in I:\pi(i)\notin I\}.
\]
This is Oxley's convention for $\lambda$~\cite[Chapter~8]{Oxley}; some work on
branch-width adds $1$, and the identity below then reads $\lambda+1=c+1$.

Three facts about $c$ are immediate. Since $\pi$ is a bijection,
$c(I)=c(I^c)$. Both $c_\pi(I)$ and $c_{\pi^{-1}}(I)$ equal
$|I|-\#\{i\in I:\pi(i)\in I\}$, so $c_\pi=c_{\pi^{-1}}$. A fixed point is
never counted, whatever its decoration.

\begin{theorem}\label{thm:identity}
For every decorated permutation $\pi$ of $[n]$, with either decoration of
each fixed point, and every cyclic interval $I$, $\lambda(I)=c(I)$.
\end{theorem}

\subsection*{Conventions}
We use the Grassmann necklace $(I_1,\dots,I_n)$ of $M_\pi$ with
$I_{i+1}=I_i$ at a loop and $I_{i+1}=(I_i\setminus\{i\})\cup\{\pi(i)\}$
otherwise, as in~\cite{Postnikov}, where
$I_i$ is the lexicographically minimal basis in the order
$i<i+1<\dots<n<1<\dots<i-1$. Let $f\colon\Z\to\Z$ be the bounded affine
permutation lifting $\pi$: $f(i+n)=f(i)+n$, $i\le f(i)\le i+n$,
$f\equiv\pi\bmod n$, with $f(i)=i$ at a loop and $f(i)=i+n$ at a
coloop~\cite[\S3]{KLS}. Knutson, Lam and Speyer describe the cyclic rank
matrix of $f$ by $r_{ab}(f)=|f((-\infty,a))\cap[a,b]|$ \cite[\S13]{KLS}, and
by~\cite[Theorem~5.1]{KLS} it records the ranks of cyclically consecutive
columns of every point of the open positroid variety of $f$. A point of the
totally nonnegative cell realizes $M_\pi$, so for every cyclic interval
$[a,b]$, with $a\le b\le a+n-1$,
\begin{equation}\label{eq:kls}
r([a,b])=\#\{i<a:\ a\le f(i)\le b\}.
\end{equation}
At a fixed point $i$ with $f(i)=i$ this gives $r(\{i\})=0$, a loop, as it
should. With the opposite orientation convention for the necklace, $\pi$ is
replaced by $\pi^{-1}$ in~\eqref{eq:kls}; since $c_\pi=c_{\pi^{-1}}$, neither
the statement nor the proof below changes. An exhaustive computer check
confirms~\eqref{eq:kls} with the orientation above through $n=9$.
For the same positroid one cannot generally substitute $\pi^{-1}$ for $\pi$.

\begin{proof}[Proof of Theorem~\ref{thm:identity}]
Write $I=[a,b]$ with $a\le b\le a+n-2$, so $I^c=[b+1,a+n-1]$. For $i<a$ we
have $f(i)\le i+n\le a+n-1$.
\begin{enumerate}[label=(\arabic*)]
\item By~\eqref{eq:kls} for the whole circle $[a,a+n-1]$,
$k=\#\{i<a:f(i)\ge a\}$.
\item By~\eqref{eq:kls} and (1),
$r(I)=\#\{i<a:a\le f(i)\le b\}=k-\#\{i<a:f(i)>b\}$.
\item By~\eqref{eq:kls} for $I^c$, splitting $i\le b$ at $a$,
\[
r(I^c)=\#\{i\le b:b<f(i)\le a+n-1\}
=\#\{i<a:f(i)>b\}+\#\{a\le i\le b:b<f(i)<a+n\}.
\]
\item Adding, $\lambda(I)=\#\{i\in[a,b]:b<f(i)<a+n\}$.
\end{enumerate}
For $i\in[a,b]$ we have $f(i)\in[i,i+n]\subset[a,b+n]$, and the residue of
$f(i)$ lies in $I$ exactly when $f(i)\in[a,b]\cup[a+n,b+n]$. So the count in
(4) is $\#\{i\in I:\pi(i)\notin I\}=c(I)$. A fixed point $i\in I$ has
$f(i)\in\{i,i+n\}$, both outside $(b,a+n)$, so it contributes to neither
side, whatever its decoration.
\end{proof}

\begin{remark}[A second proof]\label{rem:necklace}
The identity also follows from the necklace form of the interval rank,
$r([a,b])=|I_a\cap[a,b]|$~\cite[Lemma~2]{MO}, with $I_a$ the set of weak
$a$-exceedances~\cite[Definition~3]{MO}. Splitting the labels $x$ with
$\pi(x)<_ax$ according to whether $x$ and $\pi(x)$ lie in $I$, and using that
the orders $<_a$ and $<_{b+1}$ agree on $I^c=[b+1,a-1]$, one finds
$r(I)=A_I+c+\mathrm{col}(I)$, $r(I^c)=A_{I^c}+c+\mathrm{col}(I^c)$ and
$k=A_I+c+A_{I^c}+\mathrm{col}([n])$. Here $A_I$ counts the
$x\in I$ with $\pi(x)\in I$ and $\pi(x)<_ax$, $A_{I^c}$ is the same count
for $I^c$, $\mathrm{col}$ counts coloops, and $c=c(I)=c(I^c)$. Hence
$\lambda(I)=c(I)$.
\end{remark}

\begin{remark}[Literature and checks]\label{rem:check}
We have not found the identity stated in the literature. It is a short
consequence of the interval rank formulas of~\cite{KLS} and~\cite{MO}, and it
may well be known. An exhaustive computer check, which generates the bases
independently of both proofs, confirms it for every decorated permutation
with $n\le9$, that is $986{,}410$ positroids and $71{,}021{,}520$ pairs of a
positroid and an interval at $n=9$. The restriction to intervals matters: for
$\pi=(1\,3)(2\,4)$ the positroid is the uniform matroid $U_{2,4}$, and
$A=\{1,3\}$ has $\lambda(A)=2$ but $c(A)=0$.
\end{remark}

\begin{corollary}\label{cor:split}
Let $I$ be a cyclic interval.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M_\pi=M_\pi|I\oplus M_\pi|I^c$ if and only if $\pi(I)=I$.
\item $(I,I^c)$ is a $k'$-separation of $M_\pi$ in the sense
of~\cite[Chapter~8]{Oxley}, that is $|I|,|I^c|\ge k'$ and $\lambda(I)<k'$, if and
only if $|I|,|I^c|\ge k'$ and fewer than $k'$ labels of $I$ leave $I$
under~$\pi$.
\end{enumerate}
\end{corollary}

\begin{proof}
A set is a separator exactly when $\lambda$ vanishes on it, and $c(I)=0$
exactly when $\pi(I)\subseteq I$, that is $\pi(I)=I$. Part (ii) is
Theorem~\ref{thm:identity}.
\end{proof}

Part (i) is the case $\lambda=0$, which also follows from the description of
the connected components of a positroid by Ardila, Rinc\'on and
Williams~\cite[Corollary~7.9]{ARW}.

\begin{corollary}\label{cor:plabic}
Let $G$ be a reduced plabic graph whose trip permutation is $\pi$, so that
the trip starting at boundary vertex $i$ ends at $\pi(i)$~\cite[\S13]{Postnikov}.
Cut the boundary circle into the arc carrying the boundary vertices of $I$
and the arc carrying those of $I^c$. Then exactly $c(I)=\lambda(I)$ trips
start on the first arc and end on the second, and as many go the other way.
\end{corollary}

\begin{proof}
This restates the definitions, with $c(I^c)=c(I)$. A fixed point is a
lollipop, whose trip starts and ends at the same boundary vertex, and it
never joins the two arcs.
\end{proof}

The statement concerns only the endpoints of trips; nothing is claimed about
the curves themselves.

\begin{remark}\label{rem:readings}
Two more readings of $\lambda(I)$ follow from the rank function alone. If a
$k\times n$ matrix $A$ of rank $k$ realizes $M_\pi$, with column spans
$U_I$ and $U_{I^c}$, then $U_I+U_{I^c}=\R^k$, and the dimension formula gives
$\lambda(I)=\dim(U_I\cap U_{I^c})$. On the base polytope $P$ of $M_\pi$, the
linear form $x(I)=\sum_{i\in I}x_i$ has maximum $r(I)$ and minimum
$k-r(I^c)$, so the width of $P$ in the direction $x(I)$ is $\lambda(I)=c(I)$.

In fact every ordered matroid $M$ has a lattice path matroid
$\widehat M$ with the same prefix widths. Let $L,U$ be the greedy
bases scanning from the left and right respectively. Take as bases of
$\widehat M$ all $k$-sets between $L$ and $U$ in componentwise order
on increasing lists. Equivalently, for each prefix $S$ require
\[
 k-r_M(S^c)=|U\cap S|\le |B\cap S|\le |L\cap S|=r_M(S).
\]
The equalities follow by greediness. Thus every basis of $M$ qualifies
and both extrema are attained, so the enclosing base polytope preserves
$\lambda(S)$ for every prefix. It is a Mirkovi\'c--Vilonen polytope
by~\cite[Theorem~A]{Sanchez} (see also~\cite{BDK} for subdivisions).
Containment can be strict: the rank-two positroid with all pairs
except $\{2,3\}$ on four labels has $L=\{1,2\}$ and $U=\{3,4\}$,
so its envelope is uniform.
\end{remark}

A third reading measures how far the Pl\"ucker coordinates themselves are
from factorizing across the cut. For a $k\times n$ matrix $A$ and
$J\subseteq[n]$ with $|J|=k$, write $\det A_J$ for the minor on the columns
$J$ in increasing order.

\begin{proposition}\label{prop:flatten}
Let $A$ be a $k\times n$ matrix of rank $k$ realizing $M_\pi$, and let $I$ be
a cyclic interval. Let $F_I$ be the matrix with rows indexed by the subsets
$J_1\subseteq I$, columns indexed by the subsets $J_2\subseteq I^c$, and
entries $\det A_{J_1\cup J_2}$ if $|J_1|+|J_2|=k$ and $0$ otherwise. Then
\[
\operatorname{rank}F_I=2^{\lambda(I)}=2^{c(I)}.
\]
\end{proposition}

\begin{proof}
Let $v_1,\dots,v_k$ be the rows of $A$ and $\omega=v_1\wedge\dots\wedge
v_k\in\Lambda^k\R^n$, so that $\det A_J$ is the coefficient of $e_J$, the
wedge of the $e_j$, $j\in J$, in increasing order. Split
$\R^n=\R^I\oplus\R^{I^c}$, so that
$\Lambda^k\R^n=\bigoplus_p\Lambda^p\R^I\otimes\Lambda^{k-p}\R^{I^c}$. For
$J=J_1\sqcup J_2$ we have $e_J=\pm e_{J_1}\wedge e_{J_2}$, with the sign
$(-1)^{N}$, $N$ the number of pairs $(a,b)\in J_1\times J_2$ with $b<a$. If
$I=[a_0,b_0]$ does not wrap, every $b\in J_2$ is below all of $J_1$ or above
it, so $N=|J_1|\cdot|J_2\cap[1,a_0)|$, which depends only on the column
$J_2$ (in a nonzero entry $|J_1|=k-|J_2|$). Hence $F_I$ is the matrix of $\omega$ in the bases $e_{J_1}$ and
$e_{J_2}$ with some columns negated, and has the same rank. A wrapping
interval is the complement of one that does not wrap, and its matrix is the
transpose. So $\operatorname{rank}F_I$ is the rank of $\omega$ as a tensor in
$\Lambda\R^I\otimes\Lambda\R^{I^c}$.

Let $V$ be the row space. Choose a basis of $V$ consisting of a basis
$\alpha_1,\dots,\alpha_a$ of $V\cap\R^I$, with $a=k-r(I^c)$, a basis
$\beta_1,\dots,\beta_b$ of $V\cap\R^{I^c}$, with $b=k-r(I)$, and
$\lambda=k-a-b=\lambda(I)$ further vectors $x_m+y_m$ with $x_m\in\R^I$ and
$y_m\in\R^{I^c}$. Up to a nonzero factor, $\omega$ is
\[
\alpha\wedge\beta\wedge\bigwedge_{m=1}^{\lambda}(x_m+y_m)
=\sum_{T\subseteq[\lambda]}\pm\,(\alpha\wedge x_T)\otimes(\beta\wedge y_{[\lambda]\setminus T}),
\]
with $\alpha=\alpha_1\wedge\dots\wedge\alpha_a$, $x_T=\bigwedge_{m\in T}x_m$,
and so on. The projection of $V$ to $\R^I$ has dimension $r(I)=a+\lambda$
and is spanned by $\alpha_1,\dots,\alpha_a,x_1,\dots,x_\lambda$, so these are
linearly independent, and the $2^\lambda$ vectors $\alpha\wedge x_T$ are
linearly independent. The same holds for the $\beta\wedge y_{T'}$ in
$\Lambda\R^{I^c}$. A sum of $2^\lambda$ products with independent left factors
and independent right factors has rank $2^\lambda$. Finally
$\lambda(I)=c(I)$ by Theorem~\ref{thm:identity}.
\end{proof}

The first equality holds for every $k\times n$ matrix of rank $k$, with
$\lambda(I)=r(I)+r(I^c)-k$ for its matroid; positivity enters only through
$\lambda(I)=c(I)$. The second paragraph of the proof works for every subset
$I$; only the signs of the first need $I$ to be a cyclic interval. In the language of tensor
networks, $F_I$ is the matricization of the Pl\"ucker vector across the cut,
and $2^{c(I)}$ is the bond dimension of an exact factorization of it into a
part on $I$ and a part on $I^c$. The Pl\"ucker vector is a Slater determinant
with $k$ particles in $n$ modes, and $2^{\lambda(I)}$ is its Schmidt rank
across the modes $I\mid I^c$. That rank is $2$ to the number of eigenvalues of
the correlation matrix restricted to $I$ that lie strictly between $0$
and~$1$: by~\cite[(8), (11)]{Peschel} the reduced density matrix is a product
over the eigenmodes of factors with eigenvalues $\zeta_k$ and $1-\zeta_k$,
where the eigenvalues $0$ and $1$ are the limits $\varepsilon_k\to\pm\infty$, and for the projection onto the row space that number is
$r(I)-(k-r(I^c))=\lambda(I)$. A clean cut, $c(I)=0$, is exactly the case where the
Pl\"ucker vector factorizes, and Theorems~\ref{thm:count} and~\ref{thm:var}
describe $\log_2\operatorname{rank}F_{[1,j]}$ along the temperature path: about
$c_*/d$, with fluctuations of order $d^{-1/2}$.

\section{The limit at fixed temperature}\label{sec:permuton}

\subsection{Clocks and the permuton}
Write $d=\beta/n$, let $(E_i)$ be independent mean-one exponentials, and put
$X_i=e^{di}E_i$. Up to a common factor, $X_i$ is the clock of label $i$ with
the fast labels first, so $\sigma(i)$ is the rank of $X_i$ among
$X_1,\dots,X_n$. With the fast labels last the permutation is $\sigma\circ
r$, with $r(i)=n+1-i$. We write $c(I)$ for the crossing count of $\sigma$ and
$c^\last(I)$ for that of $\sigma\circ r$, and $\varphi^\first_\eps$,
$\varphi^\last_\eps$ for the two conductances~\eqref{eq:phi}.

Let
\[
F_\beta(t)=\int_0^1\bigl(1-e^{-te^{-\beta y}}\bigr)\dd y
=\frac{\Ein(t)-\Ein(te^{-\beta})}{\beta},\qquad
\Ein(z)=\int_0^z\frac{1-e^{-u}}{u}\dd u,
\]
a continuous increasing bijection $[0,\infty)\to[0,1)$, and
$T_v=F_\beta^{-1}(v)$. The permuton $\mu_\beta$ is the law of
\[
(x,u)=\bigl(U,\ F_\beta(e^{\beta U}E)\bigr),
\]
with $U$ uniform on $[0,1]$ and $E$ an independent standard exponential.
This is~\cite[Theorem~2.1]{BCD} for the rate profile $y\mapsto e^{-\beta y}$,
up to the scale invariance of the Luce law; their permutation has the same
orientation as $\sigma$ here (see also~\cite[Remark~3.3]{TV}). Both marginals are
uniform: $\Pr(u\le v)=F_\beta(T_v)=v$. For the fast labels last we use
$\mu^\last_\beta$, the image of $\mu_\beta$ under $(x,u)\mapsto(1-x,u)$.
Because both marginals are uniform, $\mu(I\times I^c)=\mu(I^c\times I)$ for
either measure.

For a cyclic interval $I\subseteq[n]$ let
$\tilde I=\bigcup_{i\in I}((i-1)/n,i/n]$, a cyclic interval of
$\R/\Z$.

\begin{theorem}\label{thm:uniform}
Fix $\beta\ge0$. Then, in probability,
\[
\sup_I\Bigl|\frac{c(I)}{n}-\mu_\beta(\tilde I\times\tilde I^c)\Bigr|\to0,
\qquad
\sup_I\Bigl|\frac{c^\last(I)}{n}-\mu^\last_\beta(\tilde I\times\tilde I^c)\Bigr|\to0,
\]
the suprema taken over all cyclic intervals $I\subseteq[n]$. More generally
$\frac1n\#\{i\in P:\sigma(i)\in V\}-\mu_\beta(\tilde P\times\tilde V)\to0$
uniformly over pairs of cyclic intervals $P,V$.
\end{theorem}

\begin{proof}
Let $F_n(t)=\frac1n\#\{j:X_j\le t\}$. Then
$\E F_n(t)=\frac1n\sum_j(1-\exp(-te^{-\beta j/n}))$ is a monotone Riemann sum,
so $|\E F_n(t)-F_\beta(t)|\le1/n$, and $\Var F_n(t)\le1/(4n)$. Bracketing
$F_\beta$ at finitely many points, and using that $F_n$ and $F_\beta$ are
monotone, gives $\Delta_n:=\sup_t|F_n(t)-F_\beta(t)|\to0$ in probability.
Put $V_i=F_\beta(X_i)$; since $\sigma(i)/n=F_n(X_i)$, we have
$|\sigma(i)/n-V_i|\le\Delta_n$.

The points $(i/n,V_i)$ are independent. For a rectangle $R=A\times B$ of
intervals, $N_n(R)=\frac1n\#\{i:i/n\in A,V_i\in B\}$ has mean
$\frac1n\sum_{i/n\in A}h_B(i/n)$ with
$h_B(x)=\Pr(F_\beta(e^{\beta x}E)\in B)$, a difference of two monotone
functions of $x$ with values in $[0,1]$. So $|\E N_n(R)-\mu_\beta(R)|\le3/n$
uniformly in $R$, and $\Var N_n(R)\le1/(4n)$. A grid of mesh $\eta$ in both
coordinates gives uniformity over all rectangles: every rectangle of
intervals lies between two grid rectangles differing by at most four strips,
each of $\mu_\beta$-mass at most $\eta$ because the marginals are uniform,
and of $N_n$-mass within $o_\Pr(1)$ of that.

Replacing $V_i$ by $\sigma(i)/n$ changes the count only for labels with
$V_i$ within $\Delta_n+1/n$ of an endpoint of the value interval, a
proportion at most $4(\Delta_n+1/n)+o_\Pr(1)$. A cyclic interval is a union
of at most two intervals. Finally $c(I)=\#\{i\in I:\sigma(i)\in I^c\}$ and
$c^\last(I)=\#\{j\in r(I):\sigma(j)\notin I\}$, and $r(I)$ rescales to the
reflection of $\tilde I$ up to $O(1/n)$.
\end{proof}

The permuton limit of~\cite{BCD} is in the weak topology; the proof above
gives the uniform form needed here directly.

\begin{theorem}\label{thm:variational}
Fix $0<\eps\le1/2$, and put
\[
\Phi_\eps(\beta)=\min\Bigl\{\frac{\mu(I\times I^c)}{\min(|I|,1-|I|)}:
I\subseteq\R/\Z\text{ a cyclic interval},\ \eps\le|I|\le1-\eps\Bigr\},
\]
with $\mu=\mu_\beta$ for $\Phi^\first_\eps$ and $\mu=\mu^\last_\beta$ for
$\Phi^\last_\eps$. The minimum is attained,
$\varphi^\first_\eps\to\Phi^\first_\eps(\beta)$ and
$\varphi^\last_\eps\to\Phi^\last_\eps(\beta)$ in probability, and
$\Phi_\eps(0)=1/2$.
\end{theorem}

\begin{proof}
Parametrize $I$ by its starting point in $\R/\Z$ and its length
$L\in[\eps,1-\eps]$, a compact set. Moving each endpoint by at most $h$
changes $I\times I^c$ inside four strips of width $h$, so the cut moves by
at most $4h$; with the denominator at least $\eps$, the objective is
continuous and the minimum is attained. Every feasible continuous interval
is within $2/n$, in each endpoint, of a rescaled feasible discrete interval,
and conversely. Hence
$|\varphi_\eps-\Phi_\eps|\le\eps^{-1}\sup_I|c(I)/n-\mu(\tilde I\times\tilde
I^c)|+O(1/(\eps n))$, which tends to $0$ by Theorem~\ref{thm:uniform}. At
$\beta=0$ the permuton is uniform, the cut is $L(1-L)$, and the ratio
$\max(L,1-L)$ is smallest, equal to $1/2$, at $L=1/2$.
\end{proof}

\begin{proposition}\label{prop:closed}
For $\beta>0$ and intervals $P=[p_1,p_2]$ and $V=[v_1,v_2]$ of $[0,1]$ with
$0<v_1<v_2<1$,
\[
\mu_\beta(P\times V^c)=(p_2-p_1)+\frac1\beta\Bigl[E_1(T_{v_2}e^{-\beta p_2})-E_1(T_{v_2}e^{-\beta p_1})
-E_1(T_{v_1}e^{-\beta p_2})+E_1(T_{v_1}e^{-\beta p_1})\Bigr],
\]
where $E_1(z)=\int_z^\infty e^{-w}w^{-1}\dd w$. At $v_1=0$ the two $T_{v_1}$
terms, with their factor $1/\beta$, are replaced by $-(p_2-p_1)$, which leaves
the two $T_{v_2}$ terms over $\beta$; and at $v_2=1$ the two $T_{v_2}$ terms
are dropped. As $\beta\downarrow0$ the right side tends to
$(p_2-p_1)(1-v_2+v_1)$, the value for the uniform permuton $\mu_0$.
\end{proposition}

\begin{proof}
Given $x$, $u>v$ if and only if $E>T_ve^{-\beta x}$, so
$\Pr(u>v\mid x)=\exp(-T_ve^{-\beta x})$. The substitution
$w=T_ve^{-\beta x}$ gives
$\int_{p_1}^{p_2}\exp(-T_ve^{-\beta x})\dd x
=\beta^{-1}[E_1(T_ve^{-\beta p_2})-E_1(T_ve^{-\beta p_1})]$, and
$\mu_\beta(P\times V^c)=\int_P\bigl(1-\Pr(u>v_1\mid x)+\Pr(u>v_2\mid x)\bigr)\dd x$.
\end{proof}

So $\mu_\beta(I\times I^c)=M(I,I)$ and $\mu^\last_\beta(I\times
I^c)=M(1-I,I)$, with $M(P,V)=\mu_\beta(P\times V^c)$. A direct quadrature of
the defining integral agrees with this closed form to within $10^{-13}$.

\subsection{Computed values}\label{sec:numerics}
Table~\ref{tab:phi} lists $\Phi_\eps(\beta)$ for both arrangements, computed
from Proposition~\ref{prop:closed} with $\eps=0.1$, by a search over
endpoints on a grid of mesh $1/400$ followed by a local search, and by a
separate search over prefixes $[0,b]$. The table and Figure~\ref{fig:phi}
use $\eps=0.1$. A second computation with $\eps=1/2$, which admits only
intervals of length $1/2$, gives the same values at every $\beta$ of the
table for both arrangements. Thus the two searches agree to the reported precision. They suggest a half-length
minimizer. We have not tested shorter lengths below $0.1$ in these searches
or proved independence of $\eps$.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{rrrrrrr}
\toprule
& \multicolumn{2}{c}{fast labels first} & \multicolumn{4}{c}{fast labels last}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-7}
$\beta$ & $\Phi^\first_\eps$ & $\beta\Phi^\first_\eps$ & $\Phi^\last_\eps$ & $\beta\Phi^\last_\eps$ & centre & $\frac12+\frac{\med Z}{2\beta}$\\
\midrule
0 & 0.500000 & 0 & 0.500000 & 0 & -- & -- \\
0.05 & 0.495668 & 0.02478 & 0.499792 & 0.02499 & 0.5539 & -- \\
0.1 & 0.491337 & 0.04913 & 0.499530 & 0.04995 & 0.5542 & -- \\
0.25 & 0.478361 & 0.11959 & 0.498423 & 0.12461 & 0.5550 & -- \\
0.5 & 0.456855 & 0.22843 & 0.495524 & 0.24776 & 0.5558 & -- \\
1 & 0.414751 & 0.41475 & 0.485886 & 0.48589 & 0.5556 & -- \\
2 & 0.337270 & 0.67454 & 0.452995 & 0.90599 & 0.5493 & -- \\
4 & 0.222848 & 0.89139 & 0.362983 & 1.45193 & 0.5287 & 0.5263 \\
8 & 0.121410 & 0.97128 & 0.227880 & 1.82304 & 0.5132 & 0.5132 \\
12 & 0.081790 & 0.98148 & 0.158439 & 1.90127 & 0.5087 & 0.5088 \\
16 & 0.061428 & 0.98285 & 0.120259 & 1.92415 & 0.5065 & 0.5066 \\
24 & 0.040961 & 0.98306 & 0.080606 & 1.93453 & 0.5044 & 0.5044 \\
32 & 0.030721 & 0.98307 & 0.060496 & 1.93588 & 0.5033 & 0.5033 \\
47 & 0.020916 & 0.98307 & 0.041193 & 1.93608 & 0.5022 & 0.5022 \\
64 & 0.015360 & 0.98307 & 0.030251 & 1.93609 & 0.5016 & 0.5016 \\
100 & 0.009831 & 0.98307 & 0.019361 & 1.93609 & 0.5011 & 0.5011 \\
190 & 0.005174 & 0.98307 & 0.010190 & 1.93609 & 0.5006 & 0.5006 \\
300 & 0.003277 & 0.98307 & 0.006454 & 1.93609 & 0.5004 & 0.5004 \\
1000 & 0.000983 & 0.98307 & 0.001936 & 1.93609 & 0.5001 & 0.5001 \\
\bottomrule
\end{tabular}
\caption{The limiting interval conductance $\Phi_\eps(\beta)$, with
$\eps=0.1$, computed from Proposition~\ref{prop:closed}. With the fast labels
first the minimizer found is $[0,1/2]$ or its complement. With the fast labels
last it has length $1/2$, and its centre is listed beside the centre
$\frac12+\med Z/(2\beta)$ of the shifted interval of
Theorem~\ref{thm:large}(b). The limits of the two product columns are
$2c_*=0.983069$ and $2\,\E|Z-\med Z|=1.936090$. All entries are numerical.}
\label{tab:phi}
\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=0.86\textwidth]{figures/phi.pdf}
\caption{$\Phi_\eps(\beta)$ for both arrangements (solid), with $\eps=0.1$,
and the large-$\beta$ limits of Theorem~\ref{thm:large} (dotted). The markers
are Monte Carlo means of $\varphi_\eps$ at $n=1000$, $2000$, $5000$ and
$10\,000$, with standard errors; filled markers are $n=10\,000$.}
\label{fig:phi}
\end{figure}

\subsection*{The minimizers}\label{sec:minimizers}
The minimizers at finite $\beta$ are known only numerically. With the fast
labels first, the minimizer found at every $\beta$ of the table is the half
interval $[0,1/2]$ or its complement. The prefix cut
$P(t)=\mu_\beta([0,t]\times(t,1])$ is concave, to rounding error, on a grid of
mesh $1/2000$ at eight values of $\beta$ between $0.05$ and $190$, and a
concave $P$ with $P(0)=P(1)=0$ makes $t=1/2$ exactly optimal among prefixes.
Neither the concavity nor the claim that no interval with two interior
endpoints does better is proved at finite $\beta$; Theorem~\ref{thm:large}(a)
gives it asymptotically. With the fast labels last, the minimizer has length
$1/2$ and its centre lies at $1/2+\delta(\beta)$, near $0.554$ for small
$\beta$; Theorem~\ref{thm:large}(b) gives $\beta\delta(\beta)\to\med Z/2$, and
the table follows this from $\beta\approx8$ on. At small $\beta$ the ratio is
nearly flat in the centre, so the offset there is a weak preference. In
particular the symmetric interval $[1/4,3/4]$ is not the minimizer at any
$\beta>0$ of the table.

\subsection*{Small temperature}
With the fast labels first the half interval gives an explicit upper bound.

\begin{proposition}\label{prop:smallbeta}
As $\beta\downarrow0$,
\[
\Phi^\first_\eps(\beta)\le2\mu_\beta\bigl([0,\tfrac12]\times(\tfrac12,1]\bigr)
=\frac12-\frac{\log2}{8}\,\beta+O(\beta^2).
\]
\end{proposition}

\begin{proof}
The half interval is feasible for every $\eps\le1/2$, which gives the
inequality. By Proposition~\ref{prop:closed},
$P(\tfrac12)=\mu_\beta([0,\tfrac12]\times(\tfrac12,1])
=\int_0^{1/2}\exp(-T_{1/2}e^{-\beta x})\dd x$, which is smooth in $\beta$. At
$\beta=0$, $T_{1/2}=\log2$ and $P(\tfrac12)=1/4$. Differentiating
$F_\beta(T_{1/2})=1/2$ gives $\partial_\beta T_{1/2}=(\log2)/2$ at $\beta=0$,
so at $\beta=0$
\[
\partial_\beta P(\tfrac12)=\int_0^{1/2}e^{-\log2}\,\log2\,\bigl(x-\tfrac12\bigr)\dd x=-\frac{\log2}{16},
\]
and the ratio $2P(\tfrac12)$ has slope $-(\log2)/8$.
\end{proof}

Equality in Proposition~\ref{prop:smallbeta} would follow if the half
interval were the minimizer, which the computations indicate but do not
prove. The table agrees with the expansion: $(1/2-\Phi^\first_\eps(0.05))/0.05
=0.08664$, against $\log2/8=0.08664$ to the digits shown. With the fast labels
last, $\Phi^\last_\eps$ leaves $1/2$ far more slowly.

\subsection*{Monte Carlo}\label{sec:mc}
Figure~\ref{fig:phi} shows Monte Carlo means of $\varphi_\eps$ at
$n=1000$, $2000$, $5000$ and $10\,000$, with $100$, $100$, $60$ and $30$
samples. They lie below $\Phi_\eps$ and rise towards it as $n$ grows, as
expected of a minimum of noisy counts. At $n=10^4$ the shortfall is
$0.2$--$1.4\%$ for $1\le\beta\le12$, and $3$--$17\%$ at $\beta=47$ and
$100$, where each cut carries only about a hundred crossings or fewer. Fits with one
correction term in $n$ do not describe this bias consistently, so no
extrapolated value is given. Without the minimum the test is sharper. At
the interval $I^*$ that minimizes in the limit, $c(I^*)/n$ is a linear
statistic, and at $n=10^4$, with $200$ samples, it matches
$\mu(I^*\times I^{*c})$ in all ten cases tested ($\beta\in\{1,4,12,47,100\}$,
both arrangements), with $|z|\le1.8$. The uniform permuton is rejected in
every case, and so, with the fast labels last, is the unreflected permuton
$\mu_\beta$ in place of $\mu^\last_\beta$.

\section{Large temperature}\label{sec:large}

Let $G=\log E$ with $E$ standard exponential, so $\E G=-\gamma$, and put
$Z=G+\gamma$. Then $\E Z=0$, $\Pr(Z>z)=\exp(-e^{z-\gamma})$, and
\[
\med Z=\gamma+\log\log2\approx0.210703,\qquad c_*=\E Z^+ .
\]

\begin{proposition}\label{prop:cstar}
$c_*=E_1(e^{-\gamma})=0.4915342824\ldots$, and
$\E|Z-\med Z|=2E_1(\log2)+\gamma+\log\log2$.
\end{proposition}

\begin{proof}
$c_*=\int_0^\infty\Pr(Z>s)\dd s=\int_0^\infty\exp(-e^{s-\gamma})\dd s$, and
$w=e^{s-\gamma}$ turns this into $\int_{e^{-\gamma}}^\infty e^{-w}w^{-1}\dd
w$. In the same way $\E(Z-\med Z)^+=\E(G-\log\log2)^+=E_1(\log2)$, while
$\E(Z-\med Z)=-\gamma-\log\log2$; and $\E|Y|=2\E Y^+-\E Y$.
\end{proof}

\begin{lemma}\label{lem:delta}
Put $\delta_\beta(v)=\log T_v-\beta v+\gamma$. Then for $x\in[0,1]$ and $v\in(0,1)$,
\[
u\le v\iff Z\le\beta(v-x)+\delta_\beta(v)
\]
under $\mu_\beta$, and for $v\in[\eps,1-\eps]$,
$|\delta_\beta(v)|\le\eta_\beta(\eps):=e^{1-\gamma-\beta\eps}+E_1(e^{\beta\eps-\gamma-1})$
whenever $\eta_\beta(\eps)<1$.
\end{lemma}

\begin{proof}
The equivalence is $e^{\beta x}E\le T_v$ rewritten with $G=Z-\gamma$. For
the bound use $\Ein(T)=\log T+\gamma+E_1(T)$. With $T=e^{\beta
v-\gamma+\delta}$, the function $g(\delta)=\beta F_\beta(T)-\beta
v=\delta+E_1(T)-\Ein(Te^{-\beta})$ is increasing, with root
$\delta_\beta(v)$. Since $\Ein(z)\le z$ and $E_1\ge0$,
$g(1)\ge1-e^{1-\gamma-\beta\eps}>0$; since $\Ein\ge0$ and $E_1$ decreases,
$g(-1)\le-1+E_1(e^{\beta\eps-\gamma-1})<0$. So the root lies in $(-1,1)$, and
there $|\delta|=|\Ein(Te^{-\beta})-E_1(T)|\le\eta_\beta(\eps)$.
\end{proof}

By Proposition~\ref{prop:closed} and the substitution $s=\beta(v-x)$, for
$I=[a,b]$ and positions $J=[p_1,p_2]$ in $[0,1]$,
\begin{equation}\label{eq:star}
\beta\mu_\beta(J\times I^c)
=\int_{\beta(b-p_2)}^{\beta(b-p_1)}\Pr(Z>s+\delta_b)\dd s
+\int_{\beta(p_1-a)}^{\beta(p_2-a)}\Pr(Z<-s+\delta_a)\dd s,
\end{equation}
with $\delta_a=\delta_\beta(a)$ and $\delta_b=\delta_\beta(b)$; the first term
is absent when $b=1$ and the second when $a=0$.

\begin{theorem}\label{thm:large}
Fix $0<\eps\le1/2$. Call a cyclic interval with $\eps\le|I|\le1-\eps$ a
near-minimizer if its ratio in the definition of $\Phi_\eps(\beta)$
(Theorem~\ref{thm:variational}) is at most $(1+o(1))$ times the minimum as $\beta\to\infty$.
An interval and its complement have the same ratio; in (b) we describe the
member of the pair that does not wrap. As $\beta\to\infty$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\beta\,\Phi^\first_\eps(\beta)\to2c_*=0.983069\ldots$, and the
near-minimizers approach $[0,1/2]$ or its complement in the sense
that their distance in symmetric-difference measure to this pair tends to zero;
\item $\beta\,\Phi^\last_\eps(\beta)\to2\,\E|Z-\med Z|
=2\bigl(2E_1(\log2)+\gamma+\log\log2\bigr)=1.936090\ldots$, and the
near-minimizers have length $1/2+o(1)$ and centre
$\frac12+\frac{\med Z}{2\beta}+o(1/\beta)$.
\end{enumerate}
\end{theorem}

The constant in (b) is $1.53\%$ below $4c_*=1.966137$, the value at the
symmetric interval $[1/4,3/4]$, and the ratio
$\Phi^\last_\eps/\Phi^\first_\eps$ tends to $\E|Z-\med Z|/c_*=1.9694$, not
to $2$. In (b) the upward crossings at the optimal interval contribute
$\E(Z-\med Z)^+=E_1(\log2)$.

\begin{proof}[Proof of (a)]
Here $J=I$. By complementation we may take $I=[a,b]$ with $L=b-a\in[\eps,1-\eps]$;
a wrapping interval has the same cut and the same denominator as its
complement. All $o(1)$ terms below are uniform in $I$: they are bounded by
$\eta_\beta(\eps/2)$ and the tails $\E(Z-\beta\eps+1)^+$ and
$\E(-Z-\beta\eps+1)^+$.

\emph{Upper bound.} For $I=[0,1/2]$, \eqref{eq:star} gives
$\int_0^{\beta/2}\Pr(Z>s+\delta_{1/2})\dd s\to\E Z^+=c_*$, so the ratio is
$2c_*/\beta\,(1+o(1))$.

\emph{Lower bound.} If $a,b\in[\eps/2,1-\eps/2]$, \eqref{eq:star} gives
$\int_0^{\beta L}[\Pr(Z>s+\delta_b)+\Pr(Z<-s+\delta_a)]\dd s\to\E Z^++\E
Z^-=2c_*$, and since $\min(L,1-L)\le1/2$ the ratio is at least
$4c_*/\beta\,(1-o(1))$. If $a<\eps/2$, then $b\in[\eps,1-\eps/2]$ and the
first term alone is at least $c_*-o(1)$; if $b>1-\eps/2$, then
$a\in(\eps/2,1-\eps]$ and the second term is at least $c_*-o(1)$. In every
case the ratio is at least $2c_*/\beta\,(1-o(1))$.

\emph{Near-minimizers.} Fix $\eta\in(0,\eps/2)$. The interior bound holds as
well when $a\ge\eta$ and $b\le1-\eta$, with its $o(1)$ bounded through
$\eta_\beta(\eta)$ and the tails at $\beta\eta$, so a near-minimizer has
$a<\eta$ or $b>1-\eta$; both at once are impossible, since $L\le1-\eps$. As
$\eta$ is arbitrary, $\min(a,1-b)\to0$. The one-sided bound then gives a
ratio at least $(c_*-o(1))/(\beta\min(L,1-L))$, so near-equality forces
$L\to1/2$.
\end{proof}

\begin{proof}[Proof of (b)]
Now $J=1-I=[1-b,1-a]$. Put $h=a+b-1$, so that $J=I-h$, and $z=\beta h$.
Then \eqref{eq:star} reads
\[
\beta\mu^\last_\beta(I\times I^c)=\int_z^{z+\beta L}\Pr(Z>s+\delta_b)\dd s
+\int_{-z}^{-z+\beta L}\Pr(Z<-s+\delta_a)\dd s.
\]
Take $\beta$ so large that $\eta_\beta(\eps/4)<1$.

\emph{Interior endpoints, $|z|\le\beta L/2$.} Let $a,b\in[\eps/4,1-\eps/4]$.
Each range extends at least $\beta L/2$ beyond its starting point, so up to
tails that vanish uniformly, the two terms are at least $\E(Z-z-\delta_b)^+$
and $\E(z+\delta_a-Z)^+$. As $y\mapsto y^+$ is $1$-Lipschitz, their sum is
at least $\E|Z-z|-|\delta_a|-|\delta_b|-o(1)\ge\E|Z-\med Z|-2\eta_\beta(\eps/4)-o(1)$,
since $\E|Z-z|$ is smallest at $z=\med Z$. Dividing by
$\min(L,1-L)\le1/2$, the ratio is at least
$2\,\E|Z-\med Z|/\beta\,(1-o(1))$.

\emph{Interior endpoints, $|z|>\beta L/2$.} Both cases put a range of length
at least $\beta L/2\ge\beta\eps/2$ on the side $s\le0$.
\begin{itemize}
\item If $z>\beta L/2$, the second range $[-z,-z+\beta L]$ contains
$[-z,-z+\beta L/2]$, and $-z+\beta L/2<0$. There $s\le0$, so
$-s+\delta_a\ge-1$, and the integrand is at least $\Pr(Z<-1)$.
\item If $z<-\beta L/2$, the first range $[z,z+\beta L]$ contains
$[z,z+\beta L/2]$, and $z+\beta L/2<0$. There $s\le0$, so $s+\delta_b\le1$,
and the integrand is at least $\Pr(Z>1)$.
\end{itemize}
Both steps use $|\delta_a|,|\delta_b|\le\eta_\beta(\eps/4)<1$. So $\beta$
times the cut is at least $(\beta\eps/2)\min(\Pr(Z<-1),\Pr(Z>1))\to\infty$,
and these intervals are far from optimal.

\emph{An endpoint near the boundary.} If $a<\eps/4$, then $b\le a+1-\eps$, so
$h\le-\eps/2$ and $|J\setminus I|\ge\eps/2$. A position $x\in J\setminus I$
at distance more than $\eps/8$ from $I$ with $|u-x|\le\eps/8$ has $u\notin
I$, so the cut is at least $\eps/2-\eps/4-\mu_\beta(|u-x|>\eps/8)$. For
$\beta\eta\ge1$,
\[
\Pr(u>x+\eta\mid x)\le\exp\bigl(-e^{\beta\eta-\gamma-E_1(1)}\bigr),\qquad
\Pr(u<x-\eta\mid x)\le e^{1-\gamma-\beta\eta},
\]
by $\log T+\gamma-Te^{-\beta}\le\beta F_\beta(T)\le\log T+\gamma+E_1(T)$
together with $\Ein(1)<1$ and $E_1(1)<1$. So the cut stays above $\eps/8$
and $\beta$ times it tends to infinity. The case $b>1-\eps/4$ is the same,
and wrapping intervals have the same cut and denominator as their complements.

\emph{Upper bound.} Take $a=\frac14+\frac{\med Z}{2\beta}$ and
$b=\frac34+\frac{\med Z}{2\beta}$. Then $z=\med Z$, $L=1/2$, and $\beta$
times the cut tends to $\E(Z-\med Z)^++\E(\med Z-Z)^+=\E|Z-\med Z|$, so the
ratio is $2\,\E|Z-\med Z|/\beta\,(1+o(1))$. Finally,
$z\mapsto\E|Z-z|$ has derivative $2\Pr(Z\le z)-1$, so it is minimal exactly
at $z=\med Z$, which locates the near-minimizers.
\end{proof}

\subsection{The crossing count at linear temperature}
Now let $\beta=dn$ with the fast labels first, and consider the cut after
$j$. As in~\cite[\S3]{TV}, $\sigma(i)-i=D_i:=A_i-B_i$ with
$A_i=\#\{l\in(i,n]:X_l<X_i\}$ and $B_i=\#\{l\in[1,i):X_l>X_i\}$, so
\[
c([1,j])=\sum_{i\le j}\one\{D_i>j-i\}.
\]
Extend the clocks to all of $\Z$ and let $D_\infty=A_\infty-B_\infty$ be the
two-sided displacement of label $0$. Given $G_0=g$, $A_\infty$ and
$B_\infty$ are independent sums of independent Bernoulli variables with means
$p_l(g)=1-\exp(-e^{g-dl})$ and $q_l(g)=\exp(-e^{g+dl})$,
$l\ge1$~\cite[Theorem~3.1]{TV}.

\begin{theorem}\label{thm:count}
With the fast labels first and $\beta=dn$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item at fixed $d>0$, $\E c([1,j])\to\E D_\infty^+$ as $\min(j,n-j)\to\infty$;
\item $d\,c([1,j])\to c_*=E_1(e^{-\gamma})$ in $L^2$ as $d\to0$ with
$dj\to\infty$ and $d(n-j)\to\infty$;
\item $d\,\E D_\infty^+\to c_*$ as $d\to0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Couple $D_i$ with a copy $D_\infty^{(i)}$ of $D_\infty$ built from the same
clocks and the clocks outside $[1,n]$. Then $D_i\le A_i\le A_\infty^{(i)}$,
and $D_i\ne D_\infty^{(i)}$ with probability at most the expected number of
missing terms,
\[
\tau_i=\frac{e^{-di}+e^{-d(n-i+1)}}{1-e^{-d}},
\]
using $\E p_l(G)=e^{-dl}/(1+e^{-dl})$ and $\E q_l(G)=1/(1+e^{dl})$. Since
$\sum_{k\ge0}\Pr(D_\infty>k)=\E D_\infty^+$, and the events
$\{D_{j-k}>k\}$ and $\{D_\infty>k\}$ each have probability at most
$\Pr(A_\infty>k)$, for every $K\le j$
\[
\bigl|\E c([1,j])-\E D_\infty^+\bigr|\le\sum_{k<K}\tau_{j-k}+2\sum_{k\ge K}\Pr(A_\infty>k).
\]
For (a), let $\min(j,n-j)\to\infty$ and then $K\to\infty$, using $\E
A_\infty\le1/(e^d-1)<\infty$.

For (b), write $Y_i=\log X_i-dj=d(i-j)+G_i$, so that $\sigma$ ranks the
$Y_i$ in increasing order, and let $S$ be the $j$-th smallest of them. For $s\in\R$ put
\[
A(s)=\#\{i\le j:Y_i>s\},\qquad B(s)=\#\{i>j:Y_i\le s\}.
\]
Then $A(S)=c([1,j])$, and since exactly $j$ of the $Y_i$ are at most $S$,
$B(S)=A(S)$. As $A$ is nonincreasing and $B$ nondecreasing, for every fixed
$s$
\[
\min\bigl(A(s),B(s)\bigr)\le c([1,j])\le\max\bigl(A(s),B(s)\bigr).
\]
Take $s_0=\E G=-\gamma$ and $h(u)=\Pr(G>s_0+u)$, which is nonincreasing. Then
$\E A(s_0)=\sum_{0\le k<j}h(dk)$, so
$\bigl|d\,\E A(s_0)-\int_0^\infty h\bigr|\le d+\int_{dj}^\infty h$, and
$\int_0^\infty h=\E(G-s_0)^+=\E Z^+=c_*$. In the same way $d\,\E B(s_0)$ is
within $d+\int_{d(n-j)}^\infty\Pr(G\le s_0-u)\dd u$ of $\E(s_0-G)^+$, which
also equals $c_*$ because $\E(G-s_0)=0$. Each of $A(s_0)$ and $B(s_0)$ is a
sum of independent Bernoulli variables, so its variance is at most its mean
and $\Var(dA(s_0))\le d\cdot d\,\E A(s_0)=O(d)$, and likewise for $B$. Hence
$dA(s_0)\to c_*$ and $dB(s_0)\to c_*$ in $L^2$, and by the sandwich so does
$d\,c([1,j])$.

For (c), the same bounds give
$\bigl|d\,\E c([1,j])-c_*\bigr|\le 2d+\int_{dj}^\infty h+\int_{d(n-j)}^\infty\Pr(G\le s_0-u)\dd u+O(\sqrt d)$,
with the $O(\sqrt d)$ uniform in $j$ and $n$. Letting $\min(j,n-j)\to\infty$ at fixed $d$ and using (a),
$|d\,\E D_\infty^+-c_*|\le2d+O(\sqrt d)$.
\end{proof}

The sandwich in (b) compares the cut with two counts at a fixed level, which
needs no bound on how far labels travel. At $j=n/2$ the two orders of limits
agree: Theorem~\ref{thm:large}(a) gives a cut of about $c_*n/\beta$ at the
half interval for fixed large $\beta$, and Theorem~\ref{thm:count} gives
$c_*/d=c_*n/\beta$ for small $d$.

\subsection*{Computations}\label{sec:count-num}
The stationary value $\E D_\infty^+$ is evaluated numerically at fixed $d$
using the conditional characteristic function and quadrature in $g$. At $13$ values of $d$ between $0.01$ and $0.5$, a fit
$c_0+C_1d+C_2d^2$ to $d\,\E D_\infty^+$ on $d\le0.05$ gives
$c_0=0.4915349$, within $10^{-6}$ of $c_*$. Monte Carlo estimates of
$d\,\E c([1,n/2])$, at $n=2000$ or $5000$ with $dj\ge20$, agree with the
quadrature values at $14$ of $15$ values of $d$ within $|z|\le1.6$, the
exception being $z=2.6$ at $d=0.07$. A linear fit on $0.01\le d\le0.05$ gives
$c_0=0.49165\pm0.00053$, and rejects the alternatives $2c_*$ and
$E_1(\log2)$ by hundreds of standard errors.

\section{Crossing counts and clean cuts}\label{sec:clean}

With the fast labels first, $c([1,j])=0$ exactly when $\sigma([1,j])=[1,j]$,
a clean cut at $j$. In units where clock $j$ has rate one, the first ring
to its right has rate $\sum_{h=1}^{n-j}e^{-dh}$. Extending both sides to infinity
and conditioning on that ring gives the stationary probability
\[
p(d)=\int_0^\infty\lambda e^{-\lambda t}\prod_{k\ge0}\bigl(1-e^{-te^{dk}}\bigr)\dd t,
\qquad\lambda=\frac1{e^d-1},
\]
of~\cite[Proposition~3.1]{Components}. Adding clocks on either side can only
destroy a clean cut, so $\Pr(c([1,j])=0)\ge p(d)$ for every finite cut.
To see the exponential rate, put $H(t)=t-\int_t^\infty\log(1-e^{-u})\,\dd u/u$.
On compact subintervals of $(0,\infty)$, $-d$ times the log of the integrand
converges uniformly to $H$ by monotone Riemann sums. Below $\delta$ bound
the product by its value at $\delta$, and above $R$ bound it by one.
The resulting tail rate bounds $H(\delta)-\delta$ and $R$ diverge at the
respective ends. Thus $-d\log p(d)\to\min H=H(\log2)=:\kappa\approx1.1524$,
since $tH'(t)=t+\log(1-e^{-t})$.
Table~\ref{tab:clean} compares the distribution of $c([1,j])$ at $j=n/2$
with this probability and with a Poisson count of the same mean. All of it
is numerical.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{rrrrrr}
\toprule
$d$ & $\E c$ & $\Var c/\E c$ & $\Pr(c=0)$, Monte Carlo & $p(d)$ & $e^{-\E c}$\\
\midrule
0.1 & 4.909 & 0.381 & one event in $20\,000$ & $4.75\cdot10^{-5}$ & $7.38\cdot10^{-3}$\\
0.15 & 3.261 & 0.387 & $0.00185\pm0.00030$ & 0.00183 & 0.0383\\
0.2 & 2.431 & 0.399 & $0.01203\pm0.00054$ & 0.01096 & 0.0880\\
0.3 & 1.613 & 0.415 & $0.06285\pm0.00077$ & 0.06269 & 0.199\\
0.5 & 0.946 & 0.462 & $0.2382\pm0.0013$ & 0.2368 & 0.388\\
\bottomrule
\end{tabular}
\caption{The crossing count $c=c([1,n/2])$ at $\beta=dn$, $n=2000$, fast
labels first: mean, variance-to-mean ratio, probability of no crossing
against the clean-cut probability $p(d)$ computed by quadrature, and the
Poisson value $e^{-\E c}$.}
\label{tab:clean}
\end{table}

\begin{itemize}
\item \emph{Clean cuts.} The frequency of $c=0$ agrees with $p(d)$ within
Monte Carlo error. The largest deviation, at $d=0.2$, is about two standard
errors and in the expected direction, since the finite-$n$ clean-cut
probability is at least $p(d)$~\cite[Proposition~3.1]{Components}.
\item \emph{Underdispersion.} The count is far from Poisson. Its
variance-to-mean ratio is $0.36$--$0.38$ for $d\le0.05$ and rises towards
$1/2$ by $d=0.5$, and $\Pr(c=0)$ lies far below $e^{-\E c}$: the ratio is
$0.61$ at $d=0.5$ and $0.0068$ at $d=0.1$.
\item \emph{Exponents.} A Poisson count with mean $c_*/d$ would have
$-d\log\Pr(c=0)\to c_*=0.4915$. The clean-cut exponent is instead
$\kappa\approx1.1524$, and $\kappa/c_*=2.345$. Quadrature of $p(d)$ gives
$-d\log p(d)=0.996$, $1.057$, $1.088$ and $1.105$ at $d=0.1$, $0.05$, $0.03$
and $0.02$, approaching $\kappa$ slowly through the prefactor
$\sqrt{\pi\log2/d}$ in~\cite[Proposition~3.3]{Components}.
\end{itemize}

So a clean cut is a large deviation of the crossing count, not the zero
class of a Poisson count with the same mean.

The underdispersion has an exact constant. Put $t_0=e^{-\gamma}$,
$p_0=e^{-t_0}=\Pr(G>s_0)$ and $q_0=1-p_0$, and
\[
V_A=E_1(t_0)-E_1(2t_0),\qquad V_B=\log2-V_A,\qquad V=q_0^2V_A+p_0^2V_B.
\]

\begin{theorem}\label{thm:var}
With the fast labels first and $\beta=dn$, as $d\to0$ with $dj\to\infty$ and
$d(n-j)\to\infty$, $d\Var c([1,j])\to V=0.1815396798\ldots$, so that
$\Var c([1,j])/\E c([1,j])\to V/c_*=0.3693326922\ldots$, and
$\sqrt d\,\bigl(c([1,j])-\E c([1,j])\bigr)$ converges in law to a centred
normal variable of variance $V$.
\end{theorem}

\begin{proof}
We use the notation of the proof of Theorem~\ref{thm:count}(b): $c=c([1,j])=A(S)=B(S)$,
and $c$ lies between $A(s)$ and $B(s)$ for every $s$. The count $A(s)$ depends only
on $G_1,\dots,G_j$ and $B(s)$ only on the other $G_i$, so the two are independent,
and each is a sum of independent indicators. Write $\bar F(x)=\Pr(G>x)=\exp(-e^x)$,
$F=1-\bar F$, $f=F'$ and $g=\bar FF$. Then $f$ and $g$ are unimodal with total
variations $2/e$ and $1/2$, and $|\bar F(x)-\bar F(y)|\le|x-y|/e$. Put
\[
\bar A(s)=\E A(s)=\sum_{k=0}^{j-1}\bar F(s+dk),\qquad
\bar B(s)=\E B(s)=\sum_{k=1}^{n-j}F(s-dk),
\]
$\xi_A(s)=A(s)-\bar A(s)$ and $\xi_B(s)=B(s)-\bar B(s)$, so that
$\Var A(s)=\sum_{k<j}g(s+dk)$ and $\Var B(s)=\sum_{k=1}^{n-j}g(s-dk)$.

\emph{Means.} A left or right Riemann sum of mesh $d$ of a function of total
variation $T$ differs from its integral by at most $dT$. We apply this to $\bar F$, $F$,
$f$ and $g$. Uniformly for $|s-s_0|\le1/2$, it bounds each of
\begin{gather*}
\bigl|d\bar A(s)-\E(G-s)^+\bigr|+\bigl|d\bar B(s)-\E(s-G)^+\bigr|,\qquad
\bigl|d\bar A'(s)+\bar F(s)\bigr|,\qquad
\bigl|d\bar B'(s)-F(s)\bigr|,\\
\Bigl|d\Var A(s)-\int_s^\infty g\Bigr|,\qquad
\Bigl|d\Var B(s)-\int_{-\infty}^s g\Bigr|
\end{gather*}
by
$\rho=2d+\int_{s_0-1/2+dj}^\infty\bar F+\int_{-\infty}^{s_0+1/2-d(n-j)}F
+\bar F(s_0-\tfrac12+dj)+F(s_0+\tfrac12-d(n-j))$,
and $\rho\to0$ because $dj\to\infty$ and $d(n-j)\to\infty$.
Since $\bar A-\bar B$ is strictly decreasing and
$\E(G-s)^+-\E(s-G)^+=s_0-s$, there is a
unique $s_d$ with $\bar A(s_d)=\bar B(s_d)=:m$, and $|s_d-s_0|\le2\rho$ once
$\rho\le1/4$. Hence $dm\to\E(G-s_0)^+=c_*$, $d\Var A(s_d)\to\int_{s_0}^\infty g$ and
$d\Var B(s_d)\to\int_{-\infty}^{s_0}g$. With $t=e^u$,
$\int_{s_0}^\infty g=\int_{t_0}^\infty(e^{-t}-e^{-2t})\,t^{-1}\dd t=V_A$, and
$\int_{\R}g=\log2$ by Frullani's integral, so the second limit is $V_B$. For $K>0$ let
$I_K=[s_d-K\sqrt d,s_d+K\sqrt d]$ and $\omega_K=\rho+(2\rho+K\sqrt d)/e$,
which tends to $0$. Once $2\rho+K\sqrt d\le1/2$, integrating the bounds on the slopes from $s_d$ gives, for
$s\in I_K$,
\begin{equation}\label{eq:lin}
\Bigl|\bar A(s)-m+\frac{p_0(s-s_d)}d\Bigr|\le\frac{\omega_K|s-s_d|}d,\qquad
\Bigl|\bar B(s)-m-\frac{q_0(s-s_d)}d\Bigr|\le\frac{\omega_K|s-s_d|}d.
\end{equation}
Finally $d(\bar A+\bar B)\le C_0$ for $|s-s_0|\le1/2$, with
$C_0=1+\E(G-s_0+\frac12)^++\E(s_0+\frac12-G)^+$.

\emph{Moments.} Write $\xi_A=\xi_A(s_d)$ and $\xi_B=\xi_B(s_d)$. By the
sandwich at $s_d$, $c-m$ lies between $\xi_A$ and $\xi_B$, so
$(c-m)^2\le\xi_A^2+\xi_B^2$ and $(c-m)^4\le\xi_A^4+\xi_B^4$. In particular, for
all $d$, $n$ and $j$,
\[
d\Var c\le d\,\E(c-m)^2\le d\Var A(s_d)+d\Var B(s_d),
\]
and the right side tends to $V_A+V_B=\log2$. A centred sum of independent
variables bounded by $1$ with variance $\sigma^2$ has fourth moment at most
$\sigma^2+3\sigma^4$; since a variance is at most the mean, $d\Var A(s_d)+d\Var B(s_d)\le C_0$, so $d^2\E(c-m)^4$ stays bounded, and $d(c-m)^2$ and
$\sqrt d(c-m)$ are uniformly integrable.

\emph{The level.} Exactly $j-A(s)+B(s)$ of the $Y_i$ are at most $s$, so $S>s$
if and only if $B(s)<A(s)$. At $s^\pm=s_d\pm K\sqrt d$, \eqref{eq:lin} gives
$\pm(\bar A-\bar B)(s^\pm)\le-K/(2\sqrt d)$ once $\omega_K\le1/4$ and $2\rho+K\sqrt d\le1/2$. Chebyshev's
inequality for the two independent counts then gives
$\Pr(S\notin I_K)\le8C_0/K^2$.

\emph{Local increments.} For $s\in[s_d,s_d+K\sqrt d]$,
$\xi_A(s_d)-\xi_A(s)=N(s)-\mu(s)$, with $N(s)=\#\{i\le j:s_d<Y_i\le s\}$ and
$\mu=\E N$. Both are nondecreasing, $\mu$ is continuous, and $\mu\le2K/\sqrt d$ by
\eqref{eq:lin}. Given $\delta>0$, take points $s_d=u_0<\dots<u_L=s_d+K\sqrt d$ at
which $\mu$ increases by at most $\delta/\sqrt d$ from one point to the next, with
$L\le2K/\delta+1$. By monotonicity,
$\sup|N-\mu|\le\max_l|(N-\mu)(u_l)|+\delta/\sqrt d$. Since $\Var N\le\mu$,
Chebyshev's inequality and a union bound show that the maximum exceeds
$\delta/\sqrt d$ with probability at most $2K(L+1)\sqrt d/\delta^2\to0$. The same
holds to the left of $s_d$ and for $B$. So
$\sqrt d\sup_{s\in I_K}|\xi_A(s)-\xi_A|$ and
$\sqrt d\sup_{s\in I_K}|\xi_B(s)-\xi_B|$ tend to $0$ in probability.

\emph{Linearization.} Since $c=A(S)=B(S)$ and $p_0+q_0=1$, we have the identity
\[
c-m=q_0\xi_A(S)+p_0\xi_B(S)+q_0e_A+p_0e_B,
\]
where $e_A=\bar A(S)-m+p_0(S-s_d)/d$ and $e_B=\bar B(S)-m-q_0(S-s_d)/d$.
On the event $S\in I_K$, \eqref{eq:lin} gives $|e_A|,|e_B|\le\omega_KK/\sqrt d$,
and $\xi_A(S)-\xi_A$ and $\xi_B(S)-\xi_B$ are local increments. Let $d\to0$ and
then $K\to\infty$. Then
\[
R_d=\sqrt d\,\bigl(c-m-q_0\xi_A-p_0\xi_B\bigr)\to0
\]
in probability, and in $L^2$ by uniform integrability.

\emph{Conclusion.} The variable $\sqrt d(q_0\xi_A+p_0\xi_B)$ is a sum of independent centred terms
bounded by $\sqrt d$, with variance $q_0^2d\Var A(s_d)+p_0^2d\Var B(s_d)\to V>0$.
By Lindeberg's theorem it converges in law to $N(0,V)$, and so does
$\sqrt d(c-m)$. By uniform integrability, $\sqrt d(\E c-m)\to0$ and
$d\,\E(c-m)^2\to V$. Hence $d\Var c\to V$, $\sqrt d(c-\E c)$ converges in law to
$N(0,V)$, and $d\,\E c\to c_*$ gives the ratio.
\end{proof}

Near $s_0$ the count $A$ falls at rate $p_0/d$ and $B$ rises at rate $q_0/d$,
and $c$ is their common value at the level $S$ where they balance. When $A$
runs high the level moves up and absorbs part of the excess, and the same holds for $B$.
This is the underdispersion: alone, the counts at a fixed level would give
$d\Var\to V_A$ or $V_B$, and the bound in the proof, $\log2$, is what the
sandwich gives without the balance. The level carries the rest, as the next
corollary shows. The ratio $V/c_*$ agrees with Table~\ref{tab:clean}'s small-$d$ values
and with $0.370$, $0.383$ and $0.357$ at $d=0.02$, $0.01$ and $0.005$
($j=n/2$, $n=20\,000$, $40\,000$ and $60\,000$; $3\,000$, $2\,000$ and $1\,000$
draws, so about $\pm0.02$).

\begin{corollary}\label{cor:joint}
Let $S$ be the $j$-th smallest $Y_i$, and let $s_d$ and $m$ be the balance
level and mean of the proof of Theorem~\ref{thm:var}, so that
$\bar A(s_d)=\bar B(s_d)=m$. In the setting of Theorem~\ref{thm:var}, the pair
$\bigl(\sqrt d\,(c([1,j])-m),\ (S-s_d)/\sqrt d\bigr)$ converges in law to a
centred normal vector with covariance matrix
\[
\Sigma=\begin{pmatrix}V&q_0V_A-p_0V_B\\q_0V_A-p_0V_B&\log2\end{pmatrix},
\qquad\det\Sigma=V_AV_B .
\]
The same holds with $m$ replaced by $\E c([1,j])$.
\end{corollary}

\begin{proof}
Lindeberg's theorem in vector form (with the Cram\'er--Wold device) shows that
$\sqrt d\,(\xi_A,\xi_B)$ converges in law to independent centred normal
variables with variances $V_A$ and $V_B$. The proof of Theorem~\ref{thm:var}
gives $\sqrt d(c-m)=\sqrt d(q_0\xi_A+p_0\xi_B)+o_P(1)$. For the level,
$c=A(S)=B(S)$ gives $(\bar A-\bar B)(S)=\xi_B(S)-\xi_A(S)$. On the event
$S\in I_K$, \eqref{eq:lin} gives $(\bar A-\bar B)(S)=-(S-s_d)/d+r$ with
$|r|\le2\omega_KK/\sqrt d$, so
$(S-s_d)/\sqrt d=\sqrt d(\xi_A-\xi_B)+o_P(1)$, the local increments vanishing
as in that proof. The pair is therefore the image of $\sqrt d(\xi_A,\xi_B)$
under the matrix with rows $(q_0,p_0)$ and $(1,-1)$, up to $o_P(1)$, which
gives $\Sigma$. That matrix has determinant $-(p_0+q_0)=-1$, so
$\det\Sigma=V_AV_B$. Finally $\sqrt d(\E c-m)\to0$ by Theorem~\ref{thm:var}'s
proof.
\end{proof}

The crossing count and the level are two projections of the same two
independent populations of clocks: the variance the count loses to the balance
reappears in the level, and $\det\Sigma$ equals $V_AV_B$, the determinant for
the two independent counts.

\subsection{Large deviations}\label{sec:ldp}
A clean cut is the event $d\,c([1,j])=0$, far from the typical value $c_*$,
and its probability decays like $e^{-\kappa/d}$. The large deviations of
$d\,c([1,j])$ at speed $1/d$ connect the two. We keep the notation of the
proofs of Theorem~\ref{thm:count}(b) and Theorem~\ref{thm:var}: $\bar
F(x)=\exp(-e^x)$, $F=1-\bar F$, $f=F'$, and the counts $A(s)$ and $B(s)$,
independent sums of independent indicators with success probabilities $\bar
F(s+dk)$, $0\le k<j$, and $F(s-dm)$, $1\le m\le n-j$. For $s,\theta\in\R$ put
\[
\Lambda_A(s,\theta)=\int_0^\infty\log\bigl(1+(e^\theta-1)\bar F(s+u)\bigr)\dd u,
\qquad
\Lambda_B(s,\theta)=\int_0^\infty\log\bigl(1+(e^\theta-1)F(s-u)\bigr)\dd u,
\]
the limits of $d\log\E e^{\theta A(s)}$ and $d\log\E e^{\theta B(s)}$, let
$J_A(s,x)=\sup_\theta[\theta x-\Lambda_A(s,\theta)]$ and
$J_B(s,x)=\sup_\theta[\theta x-\Lambda_B(s,\theta)]$, and put
\[
\Phi(s,x)=J_A(s,x)+J_B(s,x),\qquad I(x)=\inf_{s\in\R}\Phi(s,x)\qquad(x\ge0).
\]
The infimum chooses the level at which the two populations of clocks deviate
together.

\begin{theorem}\label{thm:ldp}
With the fast labels first and $\beta=dn$, as $d\to0$ with $dj\to\infty$ and
$d(n-j)\to\infty$, the variable $d\,c([1,j])$ satisfies a large deviation
principle on $[0,\infty)$ at speed $1/d$ with the good rate function $I$: for
every closed set $C$ and open set $O$ of $[0,\infty)$,
\[
\limsup d\log\Pr\bigl(d\,c([1,j])\in C\bigr)\le-\inf_CI,\qquad
\liminf d\log\Pr\bigl(d\,c([1,j])\in O\bigr)\ge-\inf_OI.
\]
\end{theorem}

\begin{proposition}\label{prop:rate}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each $x\ge0$ the infimum defining $I(x)$ is attained at exactly one
level $s(x)$. The map $x\mapsto s(x)$ is continuous on $[0,\infty)$, smooth
and strictly decreasing on $(0,\infty)$, with $s(0)=\log\log2$,
$s(c_*)=s_0$ and $s'(c_*)=(q_0V_A-p_0V_B)/V$.
\item $I$ is finite and continuous on $[0,\infty)$ and smooth on $(0,\infty)$,
strictly decreasing on $[0,c_*]$ and strictly increasing on $[c_*,\infty)$,
with $I(c_*)=0$ and $I(x)\ge x\log(x/c_*)-x+c_*$ for $x\ge c_*$.
\item $I(0)=\kappa$.
\item $I''(c_*)=1/V$, and $I'(x)\to-\infty$ as $x\downarrow0$.
\item $I$ is strictly convex.
\end{enumerate}
\end{proposition}

The rate function thus joins the two halves of this section: its curvature at
$c_*$ is the inverse of the variance constant of Theorem~\ref{thm:var}, its
value at $0$ is the clean-cut exponent, and $s'(c_*)=\Sigma_{12}/\Sigma_{11}$
is the slope of the level on the count in Corollary~\ref{cor:joint}. A single
fixed level does not suffice: $\Phi(s_0,0)=1.18257$ exceeds $\kappa=1.15242$,
and $\partial_x^2\Phi(s_0,c_*)=1/V_A+1/V_B=5.828$ exceeds $1/V=5.508$.

\begin{corollary}\label{cor:ldp}
In the setting of Theorem~\ref{thm:ldp}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $-d\log\Pr(d\,c([1,j])\le x)\to I(x)$ for $0\le x\le c_*$, and
$-d\log\Pr(d\,c([1,j])\ge x)\to I(x)$ for $x\ge c_*$;
\item $-d\log\Pr(c([1,j])=0)\to\kappa$;
\item for $x\ge0$ and $\tau>0$ there are $\eta,b>0$ such that, for all small
$d$, $\Pr\bigl(|S-s(x)|\ge\tau\bigm||d\,c([1,j])-x|\le\eta\bigr)\le e^{-b/d}$ and
$\Pr\bigl(|S-\log\log2|\ge\tau\bigm|c([1,j])=0\bigr)\le e^{-b/d}$.
\end{enumerate}
\end{corollary}

So on a clean cut the $j$-th smallest $Y_i$ sits near $\log\log2$: $e^S$
sits near $\log2$, the point where the integrand of $p(d)$
concentrates~\cite[Proposition~3.1]{Components}.

The proofs of Theorem~\ref{thm:ldp}, Proposition~\ref{prop:rate} and
Corollary~\ref{cor:ldp} are in Appendix~\ref{app:ldp}.

For integer $0\le k<\min(j,n-j)$ the finite law has an exact integral formula.
If $T$ is the
$(k+1)$-th smallest $Y_i$ with $i>j$, then $c([1,j])\le k$ if and only if
$A(T)\le k$, and $A$ is independent of $T$, so
\[
\Pr\bigl(c([1,j])\le k\bigr)=\int\Pr(A(s)\le k)\dd_s\Pr\bigl(B(s)\ge k+1\bigr),
\]
and $\Pr(c([1,j])\ge k+1)$ is the same integral with $\Pr(A(s)\ge k+1)$; both
integrands are positive and follow from recursions over the labels. This
formula agrees with simulation at $d=0.2$, $0.1$ and $0.05$, gives
$\Pr(c=0)$ within $5\cdot10^{-6}$ of $p(d)$ in relative terms, and agrees
with the means and variance ratios of Table~\ref{tab:clean} to within $0.01$.
At $d=1/N$ for nine values of $N$ from $50$ to $400$, with $j=n-j=25N$,
a fit of $-d\log\Pr(d\,c\le x)$ (for $x<c_*$) or $-d\log\Pr(d\,c\ge x)$ (for
$x>c_*$) by $I_\infty+a\,d\log(1/d)+b\,d$ gives $I_\infty$ within
$1.3\cdot10^{-4}$ of $I(x)$ at ten values of $x$ in $[0,0.24]\cup[0.72,1.2]$,
with $a$ near $-1/2$ at $x=0$, as in~\cite[Proposition~3.3]{Components}, and
near $1/2$ elsewhere. The fixed-level value $\Phi(s_0,x)$ and the Gaussian
value $(x-c_*)^2/2V$ ($0.665$ at $x=0$) are excluded at every one of these
$x$. The mean of $S$ on the event tends to $s(x)$; at $x=0$ the
extrapolated value is $-0.3665$, against $\log\log2=-0.3665$ and
$s_0=-0.5772$. These computations enter no proof.

\section{From crossings to local transfers}\label{sec:transfer}

Fix the permutation and read the sites in order from $1$ to $n$.
How much information about a selected subset of the first $i$ sites
must we retain to finish computing a minor? A crossing gives one
polynomial coordinate. To propagate arbitrary linear combinations of
partial selections we use all subsets of these coordinates. To sample
one selection with probability proportional to the square of its minor,
a single subspace and a quadratic form suffice.

\subsection{What the necklace contributes}
The simultaneous attainment of unfolding ranks on an open chain is
the tensor-train theorem of Oseledets~\cite[Theorem~2.1]{TT}.
Silvi et al.~\cite{Silvi} construct exact matrix product states for
Slater determinants. Fishman and White~\cite{FW} use local gates to
compress fermionic correlation matrices. Schuch and Bauer~\cite{SB}
develop matrix product algorithms directly for Gaussian fermionic
states. The rank calculation in
Proposition~\ref{prop:flatten} has the free-fermion interpretation
given there. Our construction specifies the spaces and maps directly
from the necklace and the nodes. It requires neither the array of
minors nor a decomposition of its unfoldings.

Suppose the necklace is loopless, so $i\in I_i$ at every step, and set
$I_{n+1}=I_1$. For distinct real nodes $x_1,\ldots,x_n$ put
\[
 D(S)=\prod_{h\in S}(X-x_h),\qquad J_i=I_i\setminus\{i\},\qquad
 P_i=D(J_i).
\]
Let $A$ have columns the coefficients of $P_i$ in ascending powers
$1,\ldots,X^{k-1}$. At increasing nodes the nonzero maximal minors
index exactly the bases of $M_\pi$, by the real polynomial form
of Galashin's open-cell theorem~\cite[Theorem~1.17]{Galashin}
given in~\cite[Corollary~1]{NSR}. Only distinctness is needed in this section
for the interval ranks and the algorithms.

Write $S_i=[1,i]$, $S_0=\varnothing$, $c_i=c(S_i)$ for $0<i<n$,
$c_0=c_n=0$, and $w=\max_{0\le i\le n}c_i$. Put
\[
 L_i=I_1\setminus S_i,\qquad R_i=I_{i+1}\cap S_i,\qquad
 W_i=D(L_i)D(R_i)\R[X]_{<c_i}.
\]
The space $W_i$ is the intersection of the two column spans at cut $i$.
Indeed, on an interval starting at $a$, the labels of $I_a$ outside
the interval persist throughout, forcing their roots in every column.
Evaluate the columns indexed by the remaining labels of $I_a$ at their
own nodes, in scanning order. Each column vanishes at the later nodes
and is nonzero at its own. This triangular minor gives the full
dimension allowed by the forced roots. By the greedy definition of
$I_a$ this is also the interval rank of the positroid.
For the two sides the forced sets are $L_i$ and $R_i$, which are
disjoint. Hence $k-|L_i|-|R_i|=c_i$ by Theorem~\ref{thm:identity}.
This also gives $W_0=W_n=0$.

\begin{theorem}[Local transfers]\label{thm:transfer}
The binary array with entry $\det A_S$ on a selection $S$ of size
$k$ and zero otherwise has an open-chain representation with bond
$\Lambda^\bullet W_i$ after site $i$. Its dimensions $2^{c_i}$ are
simultaneously minimal in this order. The block of the flattening
with $|R_i|+q$ selected prefix sites has rank $\binom{c_i}{q}$
for $0\le q\le c_i$.
\end{theorem}
\begin{proof}
Start with the scalar one. At site $i$ work in the exterior algebra of
\[
 F\R[X]_{<d},\qquad F=D(L_i)D(R_{i-1}),\qquad d=k-\deg F.
\]
Include the incoming factors, append $P_i$ on the right if selected,
then perform the following contraction if $R_i$ has gained a label $h$.
For $y=x_h$ delete one factor at a time and sum, weighting deletion of
factor $j$ by $(-1)^{j-1}$ times its value at $y$.

Indeed $L_i$ can lose only $i$, and $R_{i-1}$ persists since the
necklace removes $i$ and inserts $\pi(i)$. Both $L_i$ and $R_{i-1}$
lie in $J_i$, so $F$ divides $P_i$. A gained label lies outside
$J_i$, even when $h=i$. Thus $P_i(y)\ne0$. Splitting off a vector
evaluating to one shows that contraction lands in the exterior
algebra of the evaluation kernel, exactly $\Lambda^\bullet W_i$.
Without a gain the intermediate space already equals $W_i$.

Every later column vanishes at every earlier gained root. Thus we can
move the contractions past later right appends without extra terms or
signs. Since $R_n=I_1$, there are $k$ gains. In gain order
$y_1,\ldots,y_k$ the output for $S=\{s_1<\cdots<s_k\}$ is
\[
 \det(P_{s_b}(y_a))_{a,b=1}^k
 =\prod_{a<b}(y_b-y_a)\det A_S.
\]
Divide once by this signed Vandermonde. Other selection sizes give zero
by degree. Cutting the chain factors the flattening through its bond.
In the expansion in Proposition~\ref{prop:flatten} the prefix-only
dimension is $k-r(S_i^c)=|R_i|$. Choosing $q$ mixed factors on the
left gives $\binom{c_i}{q}$ independent pairs of left and right factors,
exactly the dimension of degree $q$ here. Summing gives minimality.
\end{proof}

For example, take $I_1=\{1,2\}$, $I_2=\{2,3\}$ and $I_3=\{3,1\}$.
At the second site the root $x_2$ is released and $x_1$ is gained.
If both sites were selected, contraction gives
$(x_1-x_2)(X-x_3)-(x_1-x_3)(X-x_2)=(x_3-x_2)(X-x_1)$.
Skipping site three and evaluating at $x_2$ leaves the signed
Vandermonde times $x_3-x_2$, as required.

\subsection{Applying a transfer}
Divide out $F$ and use ascending coefficients. Write $E$ for inclusion
in these coordinates and $v$ for $P_i/F$. At a gain define
\[
 \ell p=F(y)p(y),\qquad Qp=\frac{p(X)-p(y)}{X-y}.
\]
The local polynomial data are the release and gain nodes, $v$ and,
at a gain, $F(y)$. They can be formed directly from the root sets.

\begin{corollary}\label{cor:shears}
Given these data, applying one specified bit to a dense bond vector
costs $O((w+1)2^w)$ field operations and $O(2^w)$ working entries.
\end{corollary}
\begin{proof}
Unless a root $z$ is released, $E$ is the identity. For a release,
multiply by $X-z$ by shifting exponents up one and then updating
$b_j\gets b_j-zb_{j+1}$ for $j=0,\ldots,d-2$ in that order.
At a gain, synthetic division uses $b_j\gets b_j+yb_{j+1}$ in reverse
order, producing $(p(y),Qp)$. Keep wedges containing coordinate zero,
delete it and multiply by $F(y)$. Each shear moves occupation from
$j+1$ to an empty $j$ with no intervening sign. Right appending
component $j$ of $v$ contributes a sign for each occupied index above
$j$. There are $O(d)$ such passes over at most $2^d$ entries, with
$d=c_{i-1}+1$ at a release and $d=c_{i-1}$ otherwise, hence $d\le w+1$.
\end{proof}

\subsection{Sampling squared minors}\label{sec:sample}
For fixed $A$ the law below is a projection determinantal point
process with kernel $K=A^\top(AA^\top)^{-1}A$. Its off-diagonal
block across $S_i$ has rank $c_i$. Indeed, writing $D=K_{S_i,S_i}$
and $T=K_{S_i,S_i^c}$, the projection identity gives
$TT^\top=D-D^2$, whose rank counts precisely the eigenvalues in
$(0,1)$ discussed after Proposition~\ref{prop:flatten}.
The recursion below works without forming $K$.

General factorization
samplers are available~\cite{Poulson}. Sun, Zou and Li~\cite{Sun}
give a fermion sampler with cost linear in system size and quadratic
in particle number. Here the parameter controlling the matrices is
the local crossing count. For example, exchanging the two labels of
each consecutive pair gives $k=n/2$ and $w=1$, whereas the uniform
matroid of rank $n/2$ has $w=n/2$. Theorem~\ref{thm:sample}
uses dense Gram determinants. Theorem~\ref{thm:quadratic} reduces
the cubic dependence on width to quadratic.
We give explicit recursions in the polynomial coordinates above,
without claiming priority for width-based sampling in general.

\begin{theorem}[Prefix sampling]\label{thm:sample}
Given the local polynomial data, one can compute conditional branch
probabilities and draw a set $S$ of size $k$ with law
\[
 \Pr(S)=\frac{\det(A_S)^2}{\det(AA^\top)}
\]
using $O(n(w+1)^3)$ field operations for a backward pass and one
forward sample, storing $O(n(w+1)^2)$ scalars. The forward pass can
also continue any fixed prefix of positive probability.
\end{theorem}
\begin{proof}
Represent a decomposable state by a scalar $s$ multiplying the wedge
of the columns of a frame $Z$. Before the common Vandermonde division,
the sum of squared outputs over all suffixes has the form
\[
 C s^2\det(Z^\top GZ)
\]
with $C>0$ and $G$ positive definite on the cut space. At the right
endpoint use $C=1$ and the empty matrix, with empty determinant one.
Given outgoing $C,G$, put $U=EZ$. In both cases below the incoming
data are $Ct,E^\top H E$.

Without a gain take
\[
 t=1+v^\top Gv,\qquad H=G-Gvv^\top G/t.
\]
The two Gram determinants for $U$ and $[U,v]$ sum to the determinant
of the latter Gram matrix with one added to its last diagonal entry.
Taking the Schur complement at $t$ gives $t\det(U^\top HU)$ even for
dependent columns. Cauchy--Schwarz gives $H>0$.

With a gain put
\[
 a=\ell v=P_i(y),\qquad B=Q(I-v\ell/a),\qquad
 t=a^2,\qquad H=B^\top GB+\ell^\top\ell/a^2.
\]
Split each column $u$ as $(u-v\ell u/a)+v\ell u/a$.
In the wedge of the augmented columns $\left(\begin{smallmatrix}BU\\ \ell U/a\end{smallmatrix}\right)$,
the component omitting the last coordinate is the wedge of the
projected columns after division by $X-y$. Up to sign and a factor
$a$, this is the selected child after appending $v$ and contracting.
The component containing the last coordinate uses exactly one
$v$ term. Removing that coordinate and multiplying by $a$ gives the
unselected child up to a common sign. The components are orthogonal
in the metric induced by $\operatorname{diag}(G,1)$, so the sum of
the two squared norms is $a^2\det(U^\top HU)$ after scaling.
This includes the empty frame. The map $p\mapsto(Bp,\ell p/a)$ is
invertible since $Q$ maps $\ker\ell$ isomorphically onto the outgoing
coordinates and $a\ne0$. Thus $H>0$, and $E$ is injective in both cases.

Starting with the empty frame and $s=1$, form each child from $U$,
appending $v$ if selected. At a gain call this frame $M$ and set
$r=\ell M$. If $r=0$ the child has weight zero. Otherwise choose
$r_j\ne0$, subtract column $j$ times $r_m/r_j$ from each other
column $m$, delete $j$, apply $Q$ to the remaining columns and
multiply $s$ by $(-1)^{j-1}r_j$. Multilinearity gives precisely the
contracted wedge. Evaluate the two weights with the outgoing data.
On a positive prefix their sum is positive. Choose each child with
probability its share of this sum. These ratios telescope, the common
Vandermonde cancels and Cauchy--Binet gives the denominator.

All matrices have dimensions $O(w+1)$, discarding zero states.
Dense multiplication and determinants give the stated bounds.
\end{proof}

The draw is over bases conditional on the necklace and nodes.
It does not sample the Luce permutation. A nonzero column rescaling
simply rescales the corresponding $v$ and generally changes the law.
The bounds exclude polynomial input preparation, bit growth, random
bits and numerical conditioning. For rational data a branch of reduced
probability $p/q$ can be chosen by drawing uniformly from $q$ integers.
Following one frame gives no rank bound for the whole squared array.

\subsection{Quadratic work in the local crossing count}\label{sec:quadratic}
A sample needs only the ratios of the two completion weights. This
lets us discard both the scale of the current wedge and, at a gain,
the common factor $F(y)$ in the evaluation. In particular we need
never multiply together all the forced roots to evaluate $F(y)$.

\begin{theorem}\label{thm:quadratic}
Given a permutation with every fixed point decorated as a coloop
and distinct real nodes, put
\[
 \mathcal W_n=\sum_{i=1}^n(1+c_{i-1}+c_i)^2 .
\]
For the squared-minor law of Theorem~\ref{thm:sample}, preparing
the local polynomial data needed for sampling, computing the backward
messages and drawing one sample together cost
$O(\mathcal W_n)$ field operations and $O(\mathcal W_n)$ stored scalars. Reusing the messages, each further
sample costs $O(\mathcal W_n)$ operations with $O((1+w)^2)$ additional working
scalars, excluding the output. The same bounds hold for continuation of a positive prefix.
\end{theorem}

\begin{proof}
We first obtain the residual polynomials without constructing the
necklace. Before step $i$ maintain the set
$\mathcal A=\{\pi(j):j<i,\ \pi(j)\ge i\}$ of size $c_{i-1}$.
Indeed $I_1=\{\pi(j):\pi(j)\le j\}$ by following each inserted label
until its own turn, including a coloop. Thus the future labels in
$I_i$ consist of the surviving initial labels and those inserted
earlier in this scan. Removing $i$, the forced future labels $L_i$
and the past labels $R_{i-1}$ leaves precisely $\mathcal A\setminus\{i\}$.
Release $x_i$ exactly when $i\notin\mathcal A$, form $v$ by multiplying
the linear factors on $\mathcal A\setminus\{i\}$, and remove $i$ from $\mathcal A$
if present. Insert $\pi(i)$ in $\mathcal A$ if $\pi(i)>i$, and otherwise
gain $y=x_{\pi(i)}$. This requires at most quadratic work in
$1+c_{i-1}$, even with a list. At a gain use
$b=\ell/a=(1,y,\ldots,y^{d-1})/v(y)$, where $v(y)$ denotes the
residual polynomial evaluated at $y$. This is all the evaluation
data needed for $H$. Thus the bound includes the polynomial
preparation that Theorem~\ref{thm:sample} took as given. The scalar
multipliers of the backward messages cancel between siblings.

For a positive prefix with frame $Z$, store
\[
 \Pi=Z(Z^\top G_{\rm in}Z)^{-1}Z^\top,\qquad
 M=E\Pi E^\top,\qquad G_{\rm in}=E^\top H E .
\]
Here $\Pi=0$ for the empty frame. These expressions specify the
invariant, with no inverse computed in the algorithm. Writing $Y=EZ$,
we have $M=Y(Y^\top H Y)^{-1}Y^\top$. In the following formulas
$p_0$ is the skip probability, $\Pi_0,\Pi_1$ use the outgoing metric
$G$, and only positive branches are constructed.

\emph{No gain.} Put $g=Gv$, $u=Mg$, $r=g^\top u$. Then
\[
 p_0=\frac{t+r}{t^2},\qquad
 \Pi_0=M-\frac{uu^\top}{t+r},\qquad
 z=v-\Pi_0g,\qquad \Pi_1=\Pi_0+\frac{zz^\top}{g^\top z}.
\]
Indeed $G=H+gg^\top/t$. The determinant lemma on the frame $Y$
gives $\det(Y^\top GY)/\det(Y^\top HY)=1+r/t$.
Dividing by the backward multiplier $t$ gives $p_0$. The rank-one
inverse formula gives $\Pi_0$. The residual $z$ is $G$-orthogonal to
$Y$, so appending it adds the indicated term with
$g^\top z=z^\top Gz>0$ whenever selection has positive weight.

\emph{Gain.} Put $N=BMB^\top$ and $u=BMb^\top$. Then
\[
 p_0=bMb^\top,\qquad
 \Pi_0=N-\frac{uu^\top}{p_0},\qquad
 \Pi_1=N+\frac{uu^\top}{1-p_0}.
\]
To check this, change the columns of $Y$ to an $H$-orthonormal
basis, which leaves $M=YY^\top$ in this basis. Set $X=BY$ and
$h=bY$. Thus $X^\top GX=I-h^\top h$,
$N=XX^\top$ and $u=Xh^\top$. The selected child in
Theorem~\ref{thm:sample} has probability
$\det(I-h^\top h)=1-hh^\top$ and frame $X$. The inverse formula
gives $\Pi_1$. For a positive skip, choose the first basis vector
parallel in coefficient space to $h^\top$. Contraction removes it,
so the surviving frame has matrix
$X(I-h^\top h/(hh^\top))X^\top$ in our invariant, since $X$
is isometric on $\ker h$. This gives $\Pi_0$ and covers $p_0=1$.
If $h=0$ only selection occurs.

Finally $E$ and $Q$ act on a vector by a shift and adjacent updates
as in Corollary~\ref{cor:shears}. Their transposes reverse the order
and transpose each elementary operation. Both $B=Q(I-vb)$ and its
transpose thus have linear vector cost. Applying these maps to rows
and columns gives quadratic cost for every congruence, including
$B^\top GB$ in the backward pass. All remaining operations are
matrix-vector products, outer products or scalar operations, with
dimensions at most $1+c_{i-1}+c_i$. The stored messages depend only
on the input. During a forward pass we need only the current state,
the local data and scratch space for the two children. Summing proves the bounds.
As before, these bounds exclude random bits, bit growth and
numerical conditioning.
\end{proof}

\begin{corollary}\label{cor:work}
Take the fast labels first and decorate all fixed points as coloops.
Write $\rho=\beta/n>0$ for the log-rate spacing, denoted by $d$ in Theorem~\ref{thm:count}. Then
\[
 \E \mathcal W_n\le 3n(1+2/\rho^2).
\]
In particular, given the random permutation and nodes, sampling has
expected linear arithmetic cost for fixed $\rho$. If $\rho\to0$ and $n\rho\to\infty$, then
\[
 \E\left|\frac{\rho^2\mathcal W_n}{n}-4c_*^2\right|\longrightarrow 0.
\]
\end{corollary}
\begin{proof}
Across cut $j$, each of the $c_j$ left labels finishing to the right
forms an inversion with each of the $c_j$ right labels finishing to
the left. At separation $m$ there are at most $m$ such candidate
pairs, each inverted with probability $1/(1+e^{\rho m})$. Hence
\[
 \E c_j^2\le\sum_{m\ge1}\frac{m}{1+e^{\rho m}}
 \le\frac{1}{4\sinh^2(\rho/2)}\le \rho^{-2}.
\]
Apply $(1+x+y)^2\le3(1+x^2+y^2)$ and sum.
For the limit, on each fixed interior fraction
$\delta n\le i\le(1-\delta)n$, Theorem~\ref{thm:count}(b) gives
$\rho(1+c_{i-1}+c_i)\to2c_*$ in $L^2$ uniformly in the index
(otherwise take a violating sequence). Its square converges in
$L^1$ by Cauchy--Schwarz. The omitted indices contribute
$O(\delta+1/n)$ to the normalized $L^1$ error by the uniform bound.
Let $\delta\downarrow0$.
\end{proof}

The limit describes the sum of local work bounds. The number of
field operations per unit of this sum depends on the implementation. The estimate uses the fast-first order. For the reversal,
$c_i=\min(i,n-i)$ and $\mathcal W_n$ is of order $n^3$.

\section{Positive sampling at ordered nodes}\label{sec:positive}

Suppose now that $x_1<\cdots<x_n$. What if some sites have already been
specified, perhaps far apart? We want to sample the others without
subtraction in the weights. We first relate the law to critical
matchings, then construct a network directly from the necklace.
Two copies of its paths carry the square. We compress their joint
weights from right to left, recording how to sample the paths on the
return trip.

This uses several known principles. Critical matching coordinates come
from Galashin~\cite{Galashin}. The factor moves belong to total positivity
\cite{FZ,Koev}. Weighted domino shuffling~\cite{Propp} and Schur process
sampling~\cite{Betea} give precedents for turning local identities
into random updates. For general determinantal sampling see
\cite{Poulson,Sun}. The point here is the fit between the necklace
and the factorization. One slot per crossing suffices, and even when a
slot disappears the record can be reversed within the local quadratic
budget.

\subsection{From critical weights to gaps}
\begin{proposition}\label{prop:gap}
For the loopless necklace of Section~\ref{sec:transfer}, take a reduced
plabic graph in the bipartite conventions of~\cite{Galashin}, with black
degree-one boundary. Give each boundary edge weight one and each
internal edge labelled $p<q$ weight $\sum_{j=p}^{q-1}g_j$, where
$g_j=x_{j+1}-x_j$. The almost-perfect matching sum $Z_S$ with boundary
set $S$ covered is proportional to $|\Delta_S(A)|$ by a common
positive factor. Hence every positive-mass conditioning on site bits
admits subtraction-free probabilities in the gaps.
\end{proposition}
\begin{proof}
Set $\theta_i=\arctan(\delta x_i)$ for $\delta>0$. These angles are strictly increasing within an interval of length less than $\pi$, hence generic and admissible. The critical curve has entries
\[
 \epsilon_i \prod_{j\in J_i}\cos\theta_j\,
 (\cos t)^{k-1}\prod_{j\in J_i}(\tan t-\delta x_j).
\]
The independent common basis functions $(\sin t)^a(\cos t)^{k-1-a}$ give the coefficient matrix at scaled nodes times the displayed signed column factors. Scaling nodes multiplies coefficient row $a$ by $\delta^{k-1-a}$. Thus for every $S$, the absolute minor relative to any fixed basis $B$ is
\[
 \frac{|\Delta_S(A)|}{|\Delta_B(A)|}
 \frac{\prod_{i\in S}\prod_{j\in J_i}\cos\theta_j}
 {\prod_{i\in B}\prod_{j\in J_i}\cos\theta_j}.
\]
By Galashin~\cite[(1.2), Theorem~1.17]{Galashin} this equals the corresponding ratio of critical matching sums. Internal edges labelled $p<q$ carry
$\sin(\theta_q-\theta_p)=\delta(x_q-x_p)\cos\theta_p\cos\theta_q$.
Boundary edges have weight one. Every matching uses exactly $m=(v-k)/2$ internal edges for $v$ interior vertices, since it covers exactly $k$ boundary vertices. Hence one may cancel $\delta^m$ before taking the limit. The denominator stays positive after cancellation since a matching for $B$ exists and every limiting internal weight is positive.

Consequently with boundary weights one and internal weights $\sum_{p\le j<q}g_j$, the matching sums satisfy
\[
 Z_S/Z_B=|\Delta_S(A)|/|\Delta_B(A)|.
\]
There is no small angle parameter in the algorithm. The common multiplier can depend on the gaps. This proof does not assert coefficientwise positivity of the original determinants.

For example, join corresponding boundary vertices of two copies with
unit edges, reversing colors in one copy. Each pair either matches
inward twice or uses its joining edge. Thus the perfect matching sum
over a given word is $Z_S^2$. Forcing or forbidding joining edges
implements the pins. Divide each child sum by the parent sum.
\end{proof}

\subsection{One wire per crossing}
\begin{lemma}\label{lem:wires}
At ordered nodes the absolute minors admit a common positive rescaling
and a nonnegative path representation with $c_i$ binary slots at cut
$i$. At site $i$ put $d_i=c_{i-1}+\one_{\{\pi^{-1}(i)\ge i\}}$.
There are $s_i<d_i$ adjacent gates and the rescaled amplitudes are
homogeneous polynomials of degree $\sum_i s_i$ in the gaps with
nonnegative coefficients.
\end{lemma}
\begin{proof}
Here $A,B$ locally denote lists rather than matrices.
Use sites $1,\ldots,n$ and zero-based slots. At cut $i$ maintain

\noindent $A$ in decreasing order, the labels $a\le i$ with $\pi^{-1}(a)>i$,
and $B$ in increasing order, the labels $b>i$ with $\pi^{-1}(b)\le i$.

Each has size $c_i$. Write $D(T)=\prod_{a\in T}(X-x_a)$. In the cut space of Section~\ref{sec:transfer}, divide out the common forced polynomial $D(L_i)D(R_i)$. For residual polynomials of degree less than $c=c_i$ use
\[
 H_j=D(A[0:j])D(B[j+1:c]),\quad 0\le j<c .
\]
Slices exclude the upper endpoint. This is a basis by triangular evaluation at $A$ since the two lists are disjoint. The proof still holds for either list reordered, or a dummy first entry of $B$, which no product uses. The empty space carries only the scalar exterior state.

\smallskip\noindent\emph{One site.}\quad

Start with the previous cut. When $i$ is released ($\pi^{-1}(i)\ge i$), prepend $i$ to $A$ and a dummy to $B$. Multiplying by $X-x_i$ identifies the old slot $j$ with slot $j+1$, so prepend an empty wire. Otherwise replace the first entry $i$ of $B$ by the dummy, leaving all polynomials unchanged. Both lists now have size $d_i$. The candidate after removing common forced roots is $H_0$. Indeed, among labels greater than $i$, the roots with inverse at least their own label are still forced on the left, and those with inverse less than $i$ are precisely the remaining real entries of $B$. Labels below $i$ still present are exactly the already gained roots. Equivalently this partition follows by removing $i$ and inserting $\pi(i)$ in each necklace update.

For a take, insert an occupied slot zero, rejecting an already occupied zero (set its bit, without shifting other slots). This prepends the factor rather than appending it. The sign difference depends only on the current exterior degree, fixed by the prefix. Skip acts identically. Then use one of two sweeps.

\emph{Gain} $h=\pi(i)\le i$. Move $h$ left to the front of $A$. In a swap of slots $t-1,t$, write $l=h$, $j=A_{t-1}$, $r=B_t$ before the swap. Here $l<j<r$. Only $H_t$ changes. Its old factor $X-x_j$ is replaced by the convex combination of $X-x_l$ in new $H_t$ and $X-x_r$ in $H_{t-1}$, with coefficients $(x_r-x_j)/(x_r-x_l)$ and $(x_j-x_l)/(x_r-x_l)$ respectively. At the front only $H_0$ evaluates nontrivially at $x_h$. Require occupancy there and delete that slot and the heads of both lists. The remaining factors divide by $X-x_h$ and are exactly the next basis. The signed evaluation of the full first factor is nonzero and common to all choices at this site. Omit it. This includes a simultaneous release and gain.
\emph{No gain} $h>i$. Put $h$ in the dummy slot of $B$ and bubble it right into order. For a swap at $t,t+1$ put $l=A_t$, $j=B_{t+1}$, $r=h$. Again $l<j<r$. Only $H_t$ changes. Its old factor $X-x_j$ expands using $X-x_r$ in the new slot $t$ and $X-x_l$ in slot $t+1$, with coefficients $(x_j-x_l)/(x_r-x_l)$ and $(x_r-x_j)/(x_r-x_l)$. The cut lists are now correct.

These are instances of linear interpolation in the root. In either direction an occupied source slot can stay or move to its empty neighbor. Movement never passes another occupied slot, so all surviving exterior coefficients are nonnegative. If both are occupied only stay contributes. An empty source is unchanged. Multiply the whole exterior operator once by $x_r-x_l$, including on the vacuum. We can thus use the two interval gap sums for stay and move and their sum for an empty source. The unscaled one-particle maps are adjacent triangular maps, but the scalar multiplication here acts once on each sector, not once per particle.

Contractions, forced-root inclusions and candidate insertions implement Theorem~\ref{thm:transfer}. Moving all evaluations to the end gives the determinant evaluated at the gained labels in gain order, hence the coefficient minor times the common signed Vandermonde. All discarded magnitudes and introduced denominators are independent of the word. Nonzero final coefficients therefore equal a common positive multiple of the absolute minors. Wrong cardinalities cannot reach the terminal scalar. The possible signs from prepend operations depend only on the bit string, not on an internal route.
Each swap contributes one linear weight on every route, including
on the vacuum. A sweep moves a single entry at most $d_i-1$ places.
If there is no release, $i$ was in the previous $B$, so $d_i\ge1$.
\end{proof}

\subsection{Weights of paired paths}
\begin{lemma}\label{lem:factors}
Given the gate weights of Lemma~\ref{lem:wires}, a sweep of suffix
weights and updates along a specified prefix each use
$O(\sum_i d_i^2)$ arithmetic. The positive evaluation of both child
masses along one path uses $O(\sum_i d_i^3)$ arithmetic in total.
These bounds allow $O(\sum_i d_i^2)$ stored scalars and count operations
on leading terms at unit cost.
\end{lemma}

\subsection{Drawing a basis by reversing the sweep}
\begin{theorem}\label{thm:reverse}
For a loopless necklace at increasing nodes, fix any subset of site
bits in advance. Given the gate weights, one can reject zero total
mass or draw a completion with probability proportional to
$\Delta_S(A)^2$. Preparation and each draw take $O(\sum_i d_i^2)$
arithmetic operations and local categorical choices with
$O(\sum_i d_i^2)$ storage. The weight calculations are subtraction-free
with separate integer exponents and structural zeros.
\end{theorem}
The proofs of Lemma~\ref{lem:factors} and Theorem~\ref{thm:reverse} are in
Appendix~\ref{app:positive}.

The extra random choices recover a word without reporting its successive
conditional probabilities. Thus the cubic overlap calculation remains
useful for a prescribed sequence of probability queries.

\begin{corollary}\label{cor:positivework}
With fast labels first, fixed points decorated as coloops and
$\rho=\beta/n>0$ fixed, the expected arithmetic cost of preparing the
record and making one draw or rejecting infeasible pins is $O_\rho(n)$,
including direct addition of the input gaps.
\end{corollary}
\begin{proof}
Since $d_i\le 1+c_{i-1}$, Corollary~\ref{cor:work} controls the sum
of squared widths. Write $\Omega_i$ for the distance between the extreme
entries of the two cut lists together, zero for empty lists. For each
swap $g$ let $L_g$ be the length $r-l$ of the interval of gaps it uses.
For the finishing-position permutation $\sigma$, the endpoints are positions. Put $q=e^{-\rho}$. If $\sigma(j)-j\ge r\ge1$, at least $r$ labels larger than $j$ finished before it. One is at distance at least $r$. A union bound over these possible inversions gives probability at most $q^r/(1-q)$. The same bound holds for $j-\sigma(j)\ge r$ by counting smaller labels finishing later.

For a nonempty cut put $a=\min A$ and $b=\max B$ for $\sigma$. Thus $a$ is the earliest position occupied by a label greater than $i$, and $b$ the latest occupied by a label at most $i$. If $b-a\ge t$, then either $b-i$ or $i+1-a$ is at least $u=\lceil(t+1)/2\rceil$. In the first case some $j\le i$ has positive displacement at least $u+i-j$. In the second some $j>i$ has negative displacement of magnitude at least $u+j-i-1$. Summing the two geometric tails gives
\[
  \Pr(\Omega_i(\sigma)\ge t)\le 2q^{\lceil(t+1)/2\rceil}/(1-q)^2,\qquad t=1,2,\ldots .
\]
We therefore have uniformly bounded second span moments at fixed spacing. No independence between crossings and spans is needed.

At each site a left-moving swap lies in the old cut span, including a possible newly released label between the endpoints. A right-moving swap lies in the new cut span. Thus $\sum_g L_g\le \sum_i s_i(\Omega_{i-1}+\Omega_i)$ has expectation $O_\rho(n)$ by Cauchy--Schwarz and the two moment bounds. This proves expected linear arithmetic including direct gap sums.
\end{proof}

\subsection{A small comparison}
We compared exact rational reversal with a dense binary64 projection
sampler using QR of the transposed coefficient matrix and sequential
conditioning. We used equally spaced nodes, $n=16,32$, fast labels
first at $\rho=0,1/4,1$ and last at $\rho=1$. Each cell uses three
clock inputs and reports the median of the three within-input median
times for preparation and one draw (three runs per input).
Dense QR was faster in six cells. Reversal was faster in the two
cells of width one. At $n=32$, $\rho=1$ the times in milliseconds
were $0.80$ versus $1.67$ with fast labels first and $34.14$ versus
$1.50$ with fast labels last (widths 15--16). On the first reversal
path for each input the largest observed absolute discrepancy between
binary64 conditionals and the rational calculation of
Lemma~\ref{lem:factors} was about $2.5\cdot10^{-11}$ over 576 decisions.
The two rational procedures share the gate construction. These are
implementation measurements on selected inputs, with no certification
of numerical error or general speed advantage.

\section{Questions}\label{sec:questions}

The finite-temperature minimizers are the first question. The computations
say that with the fast labels first the half interval is the exact minimizer
at every $\beta$, and that with the fast labels last the minimizer has length
exactly $1/2$; with Proposition~\ref{prop:smallbeta} the first would give the
small-$\beta$ expansion of $\Phi^\first_\eps$ with equality, and both would
make $\Phi_\eps$ independent of $\eps$. A proof of concavity of the prefix
cut, together with an argument that intervals with two interior endpoints
never beat prefixes, would settle the first.

The second concerns the prefactors. Theorem~\ref{thm:ldp} determines
$d\log\Pr(d\,c([1,j])\le x)$ only up to $o(1)$. The computations of
Section~\ref{sec:ldp} suggest $\Pr(d\,c([1,j])\le x)\asymp
d^{1/2}e^{-I(x)/d}$ for $0<x<c_*$, with an analogous question for the upper tail above $c_*$. At zero the
two-sided stationary probability $p(d)$ has order $d^{-1/2}e^{-\kappa/d}$
~\cite[Proposition~3.3]{Components}. A finite cut needs additional control of truncation
for a prefactor comparison; a local
limit theorem under the tilted law at the level $s(x)$ would give the
constants. In every case computed the law of $c([1,j])$ is also log-concave.
For a uniform permutation the crossing count is hypergeometric, hence a sum of
independent indicators; whether this persists along the temperature path is
open.

\appendix

\section{Proofs for the large deviations}\label{app:ldp}

We keep the notation of Section~\ref{sec:ldp}.

\begin{proof}[Proof of Proposition~\ref{prop:rate}]
\emph{The cumulant functions.} Let $\lambda(v)=\log(\bar F(v)/F(v))$, which
decreases from $+\infty$ to $-\infty$ with $\lambda'(v)=-e^v/F(v)$, let
$\sigma(y)=1/(1+e^{-y})$, and let $\alpha_+(s)=\int_s^\infty\bar F=E_1(e^s)$ and
$\alpha_-(s)=\int_{-\infty}^sF=\Ein(e^s)$, so that
$\alpha_+(s)-\alpha_-(s)=s_0-s$ and $\alpha_\pm(s_0)=c_*$. Substituting
$v=s\pm u$, $\partial_\theta\Lambda_A=\int_s^\infty\pi_A$ and
$\partial_\theta\Lambda_B=\int_{-\infty}^s\pi_B$, with
$\pi_A(v)=\sigma(\theta+\lambda(v))$ and $\pi_B(v)=\sigma(\theta-\lambda(v))$;
these and all further derivatives converge, since $\sigma(\lambda)=\bar F$ and
$\sigma(-\lambda)=F\le e^v$. So $\Lambda_A$ and $\Lambda_B$ are smooth,
strictly convex in $\theta$, and $\partial_\theta\Lambda_A(s,\cdot)$ increases
from $0$ to $\infty$ with value $\alpha_+(s)$ at $\theta=0$; likewise for $B$
with $\alpha_-(s)$. For $x>0$ there are therefore unique tilts
$\theta_A(s,x)$ and $\theta_B(s,x)$, smooth in $(s,x)$, with
$\partial_xJ_A=\theta_A$ and $\partial_xJ_B=\theta_B$; $\theta_A$ has the
sign of $x-\alpha_+(s)$ and $\theta_B$ that of $x-\alpha_-(s)$. At $x=0$,
$J_A(s,0)=-\int_s^\infty\log F$ and $J_B(s,0)=-\int_{-\infty}^s\log\bar F=e^s$.
$J_A$ and $J_B$ are continuous on $\R\times[0,\infty)$: they are lower
semicontinuous as suprema, smooth for $x>0$, and near $(s,0)$ they are bounded
by their continuous values at $x=0$, since $J_A(s',\cdot)$ decreases on
$[0,\alpha_+(s')]$. Since $\log(1+z)\le z$, $\Lambda_A\le(e^\theta-1)\alpha_+$
and $\Lambda_B\le(e^\theta-1)\alpha_-$, so that
\[
J_A(s,x)\ge h(x;\alpha_+(s)),\quad J_B(s,x)\ge h(x;\alpha_-(s)),\qquad
h(x;\mu)=x\log(x/\mu)-x+\mu.
\]

\emph{Derivatives.} Put $Z_A=F(s)+e^{\theta_A}\bar F(s)$,
$Z_B=\bar F(s)+e^{\theta_B}F(s)$, write $\pi_A=e^{\theta_A}\bar F(s)/Z_A$ and
$\pi_B=e^{\theta_B}F(s)/Z_B$ for the values at $v=s$, and put
$a_A=1/\partial^2_\theta\Lambda_A$, $a_B=1/\partial^2_\theta\Lambda_B$,
$\nu_A=(e^{\theta_A}-1)f(s)/Z_A$ and $\nu_B=(e^{\theta_B}-1)f(s)/Z_B$, all at
the tilts. Since $\partial_s\Lambda_A=-\log Z_A$, $\partial_s\Lambda_B=\log
Z_B$, $\partial_s\partial_\theta\Lambda_A=-\pi_A$ and
$\partial_s\partial_\theta\Lambda_B=\pi_B$, differentiation gives
$\partial_sJ_A=\log Z_A$, $\partial_sJ_B=-\log Z_B$ and
\begin{equation}\label{eq:hess}
\nabla^2J_A=a_A\begin{pmatrix}\pi_A^2&\pi_A\\\pi_A&1\end{pmatrix}
-\begin{pmatrix}\nu_A&0\\0&0\end{pmatrix},\qquad
\nabla^2J_B=a_B\begin{pmatrix}\pi_B^2&-\pi_B\\-\pi_B&1\end{pmatrix}
-\begin{pmatrix}\nu_B&0\\0&0\end{pmatrix}
\end{equation}
in the coordinates $(s,x)$. As $Z_A-1=(e^{\theta_A}-1)\bar F(s)$ and
$Z_B-1=(e^{\theta_B}-1)F(s)$, $\partial_sJ_A$ has the sign of
$x-\alpha_+(s)$ and $\partial_sJ_B$ that of $\alpha_-(s)-x$.

\emph{Two inequalities.} Let $\chi(v)=F(v)e^{-v}=(1-e^{-t})/t$ with $t=e^v$,
which decreases strictly from $1$ to $0$, and $r(s)=1/\chi(s)$. By the formula
for $\lambda'$, $\pi_A(1-\pi_A)=-\pi_A'\chi$ and $\pi_B(1-\pi_B)=\pi_B'\chi$.
As $\pi_A$ decreases from $\pi_A(s)$ to $0$ on $[s,\infty)$ and $\pi_B$
increases from $0$ to $\pi_B(s)$ on $(-\infty,s]$,
\[
1/a_A=\int_s^\infty(-\pi_A')\chi<\chi(s)\pi_A,\qquad
\chi(s)\pi_B<1/a_B=\int_{-\infty}^s\pi_B'\chi<\pi_B,
\]
so $a_A\pi_A>r(s)>a_B\pi_B>1$. Hence
$\partial_s\partial_x\Phi=a_A\pi_A-a_B\pi_B>0$. Next, $\nu_A=e^s(Z_A-1)/Z_A$
and $\pi_A=(Z_A-F)/Z_A$ give
$\partial_s^2J_A>r\pi_A-\nu_A=e^s\bar F(s)/F(s)>0$, and $\pi_B=(Z_B-\bar
F)/Z_B$, $\nu_B=\rho(Z_B-1)/Z_B$ with $\rho=e^s\bar F/F=t/(e^t-1)<1$ give
$\partial_s^2J_B>\pi_B-\nu_B\ge F(s)/Z_B>0$ if $Z_B\ge1$, while
$\nu_B<0$ if $Z_B<1$. So $\partial_s^2\Phi>0$ on $\R\times(0,\infty)$; at
$x=0$, $\Phi(s,0)=e^s-\int_s^\infty\log F$ has $\partial_s^2\Phi=e^s+f/F>0$.

\emph{(a) and (b).} For $x>0$, let $W(x)$ be the interval between the
solutions of $\alpha_+(s)=x$ and $\alpha_-(s)=x$. Right of $W(x)$ both
$\partial_sJ_A$ and $\partial_sJ_B$ are positive, left of it both are
negative, so $\Phi(\cdot,x)$ attains its infimum, only in $W(x)$. On $W(x)$
both tilts are $\le0$ if $x\le c_*$ and $\ge0$ if $x\ge c_*$. Being strictly
convex, $\Phi(\cdot,x)$ has a unique minimizer $s(x)$, where
$\partial_s\Phi=0$, that is, $Z_A=Z_B$. By the implicit function theorem $s$
is smooth on $(0,\infty)$ with $s'=-\partial_s\partial_x\Phi/\partial_s^2\Phi<0$.
For $x$ in a bounded set the bounds by $h$ keep the minimizers in a fixed
compact set, since $\alpha_+(s)\to\infty$ as $s\to-\infty$ and
$\alpha_-(s)\to\infty$ as $s\to\infty$; with the
continuity of $\Phi$ this gives the continuity of $s$ and $I$ at $0$. On
$(0,\infty)$, $I(x)=\Phi(s(x),x)$ is smooth with $I'(x)=\theta_A+\theta_B$ at
$(s(x),x)$, which is negative on $(0,c_*)$ and positive on $(c_*,\infty)$,
since both tilts vanish only when $x=\alpha_+(s)=\alpha_-(s)$, that is
$s=s_0$ and $x=c_*$. At $c_*$, $W=\{s_0\}$ and
$\Phi(s_0,c_*)=0$. For every $s$ one of $\alpha_+(s)$, $\alpha_-(s)$ is at
most $c_*$, so $\Phi(s,x)\ge h(x;c_*)$ for $x\ge c_*$. The level sets of $I$ are
therefore compact.

\emph{(c).} $\Phi(s,0)$ has derivative $e^s+\log F(s)$, which increases and
vanishes exactly when $F(s)=e^{-e^s}=\bar F(s)$, that is $e^s=\log2$. With
$t=e^v$, $I(0)=\log2+\int_{\log2}^\infty-\log(1-e^{-t})\,t^{-1}\dd t=\kappa$,
by the definition of $H$ in Section~\ref{sec:clean}.

\emph{(d) and (e).} Differentiating $I'(x)=\partial_x\Phi(s(x),x)$,
\begin{equation}\label{eq:conv}
I''=\frac{\det\nabla^2\Phi}{\partial_s^2\Phi}
=\frac{a_Aa_B(\pi_A+\pi_B)^2-(\nu_A+\nu_B)(a_A+a_B)}{\partial_s^2\Phi}
\end{equation}
at $(s(x),x)$, by~\eqref{eq:hess}. At $(s_0,c_*)$ the tilts vanish, so
$\nu_A=\nu_B=0$, $\pi_A=p_0$, $\pi_B=q_0$, and $1/a_A=\int_{s_0}^\infty\bar
FF=V_A$, $1/a_B=V_B$ as in the proof of Theorem~\ref{thm:var}. This gives
$I''(c_*)=1/(p_0^2V_B+q_0^2V_A)=1/V$ and
$s'(c_*)=-(a_Ap_0-a_Bq_0)/(a_Ap_0^2+a_Bq_0^2)=(q_0V_A-p_0V_B)/V$. As
$x\downarrow0$ the level $s(x)$ stays in a compact set and $\partial_\theta\Lambda_A(s,\theta)$
is bounded below there for each fixed $\theta$, so both tilts tend to
$-\infty$, and so does $I'$. For convexity it remains to check that the
numerator in~\eqref{eq:conv} is positive. If $x\le c_*$, both tilts are
$\le0$, so $\nu_A,\nu_B\le0$. If $x>c_*$, then $s(x)<s_0$, so $t=e^{s(x)}<e^{-\gamma}$
and $r=t/(1-e^{-t})<1.31$; both tilts are $\ge0$ and $Z_A=Z_B=:Z\ge1$, so
$\nu_A+\nu_B=r(Z-1)/Z$, $\pi_A=(Z-F)/Z$ and $\pi_B=(Z-\bar F)/Z$. With
$1/a_A<\pi_A/r$ and $1/a_B<\pi_B$,
\[
(\nu_A+\nu_B)\Bigl(\frac1{a_A}+\frac1{a_B}\Bigr)
<\frac{(Z-1)\bigl(Z-F+r(Z-\bar F)\bigr)}{Z^2}
\le\frac{(2Z-1)^2}{Z^2}=(\pi_A+\pi_B)^2,
\]
because the difference of the last two numerators is
$(3-r)Z(Z-1)+1+(F+r\bar F)(Z-1)>0$. Hence $I''>0$ on $(0,\infty)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ldp}]
\emph{One level.} Fix $s$. The function
$u\mapsto\log(1+(e^\theta-1)\bar F(s+u))$ is monotone and tends to $0$, and
it is integrable on $[0,\infty)$, so the Riemann sum
$d\log\E e^{\theta A(s)}=d\sum_{k<j}\log(1+(e^\theta-1)\bar F(s+dk))$ tends
to $\Lambda_A(s,\theta)$ because $dj\to\infty$; likewise
$d\log\E e^{\theta B(s)}\to\Lambda_B(s,\theta)$ because $d(n-j)\to\infty$.
These limits are finite and differentiable in $\theta$, so by the
G\"artner--Ellis theorem~\cite[Theorem~2.3.6]{DZ} $dA(s)$ and $dB(s)$ satisfy
large deviation principles at speed $1/d$ with the rate functions
$J_A(s,\cdot)$ and $J_B(s,\cdot)$. By Chernoff's bound,
$\limsup d\log\Pr(dA(s)\ge y)\le-J_A(s,y)$ for $y\ge\alpha_+(s)$ and
$\limsup d\log\Pr(dA(s)\le y)\le-J_A(s,y)$ for $y\le\alpha_+(s)$, and the
same for $B$ with $\alpha_-(s)$. Also, for every $d$, $\log(1+z)\le z$ gives
$\Pr(dA(s)\ge y)\le e^{-h(y;d\E A(s))/d}$ for $y\ge d\E A(s)$ and
$\Pr(dA(s)\le y)\le e^{-h(y;d\E A(s))/d}$ for $y\le d\E A(s)$, and the same
for $B$.

\emph{Lower bound.} Let $x\in O$ and $U=(x-\eta,x+\eta)\cap[0,\infty)\subseteq
O$. For every $s$, if $dA(s)$ and $dB(s)$ lie in $U$, so does $d\,c([1,j])$, by the
sandwich. By independence and the lower bounds at one level,
$\liminf d\log\Pr(d\,c([1,j])\in O)\ge-\Phi(s,x)$. Minimize over $s$ and $x$.

\emph{Exponential tightness.} By the sandwich at $s_0$ and the bounds by $h$,
$\limsup d\log\Pr(d\,c([1,j])\ge X)\le-h(X;1)$ for $X\ge1$. Since $S>s$ if and only
if $B(s)<A(s)$, $\{S>M\}\subseteq\{dA(M)>1\}\cup\{dB(M)<1\}$, so
$\limsup d\log\Pr(S>M)\le-\min\bigl(h(1;\alpha_+(M)),h(1;\alpha_-(M))\bigr)$,
which tends to $-\infty$ with $M$; likewise for $S<-M$.

\emph{Upper bound.} Fix $M$, $X$, and $\delta,\eta\in(0,1/2]$, let $\omega$
be a modulus of continuity of $J_A$ and $J_B$ on
$[-M-1,M+1]\times[0,X+1]$, and let $s_l=-M+l\delta$. Let $x\in[0,X]$. If
$|d\,c([1,j])-x|\le\eta$ and $S\in[s_l,s_{l+1}]$, then $c=A(S)=B(S)$ and
monotonicity give $dA(s_l)\ge x-\eta$, $dA(s_{l+1})\le x+\eta$,
$dB(s_{l+1})\ge x-\eta$ and $dB(s_l)\le x+\eta$. Bounding the probability by
the smaller of the two probabilities for $A$ times the smaller of the two for
$B$, and using the bounds at one level and the facts that $\alpha_\pm$ are
$1$-Lipschitz and $J_A(s,\alpha_+(s))=J_B(s,\alpha_-(s))=0$, the cell
contributes at most $-\Phi(s_l,x)+2\omega(\delta+\eta)$ to $\limsup
d\log\Pr$. (If neither probability for $A$ is controlled, then $x$ is within
$\delta+\eta$ of $\alpha_+(s_l)$ and $J_A(s_l,x)\le\omega(\delta+\eta)$.) So
\[
\limsup d\log\Pr\bigl(|d\,c([1,j])-x|\le\eta\bigr)
\le\max\bigl(-I(x)+2\omega(\delta+\eta),\,-R(M)\bigr),
\]
with $R(M)\to\infty$ from the tightness of $S$. For a closed set $C$, cover
$C\cap[0,X]$ by finitely many such intervals, add $\Pr(d\,c([1,j])>X)$, and let
$\delta,\eta\to0$, then $X,M\to\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ldp}]
For $x>0$, (i) follows from Theorem~\ref{thm:ldp} with the sets $[0,x]$ and $[0,x)$, or
$[x,\infty)$ and $(x,\infty)$, by the monotonicity and continuity of $I$.
(ii) also gives (i) at $x=0$. For every $s$, $\Pr(c([1,j])=0)\ge\Pr(A(s)=0)\Pr(B(s)=0)
=\prod_{k<j}F(s+dk)\prod_{m\le n-j}\bar F(s-dm)$, and $d$ times its logarithm
tends to $-\Phi(s,0)$; take $e^s=\log2$. The upper bound is
$\Pr(c([1,j])=0)\le\Pr(d\,c([1,j])\le\eta)$ and $I(\eta)\to\kappa$. (iii) By
strict convexity, $\Phi(s,x)\ge I(x)+g$ for $|s-s(x)|\ge\tau/2$, with $g>0$.
Keeping in the upper bound only the cells that meet $\{|s-s(x)|\ge\tau\}$,
with $\delta<\tau/2$, $2\omega(\delta+\eta)<g/3$ and $M$ with $R(M)>I(x)+g$,
bounds the probability
of $\{|d\,c([1,j])-x|\le\eta,\ |S-s(x)|\ge\tau\}$ by $e^{-(I(x)+2g/3+o(1))/d}$,
while the conditioning event has probability at least $e^{-(I(x)+o(1))/d}$ by the open-set lower bound;
for $\{c([1,j])=0\}$ use (ii).
\end{proof}

\section{Proofs for positive sampling}\label{app:positive}

We keep the notation of Section~\ref{sec:positive}.

\begin{proof}[Proof of Lemma~\ref{lem:factors}]
Pair two copies using the same site bits. At a cut the table on masks
$S,T$ sums the products of their path weights over the common words
on the processed side. For a fixed prefix there is just one word.
For a square matrix $M$ write $\mathcal C(M)_{S,T}=\det M_{S,T}$ for equally sized masks, with empty minor one and unequal sizes zero. Store the paired table as $c\mathcal C(M)$. Start with the empty matrix and $c=1$. Use a positive indeterminate $e$ tending to zero. The representation is exact for regularized tables and their entrywise limits recover the original tables. Neither $M$ nor $c$ needs a finite nonzero limit separately.

A gate with source $i$, neighbor $j$, stay weight $a$ and move weight $b$ has normalized one-particle matrix $T$ replacing column $i$ of the identity by $(a e_i+b e_j)/(a+b)$, where $e_i$ denotes a coordinate vector. This removes the common scale $a+b$ on every sector. Its exterior action is $\mathcal C(T)$ by adjacency. Cauchy--Binet gives $M\gets T M T^\top$ forward and $M\gets T^\top M T$ backward. For the first coordinate, indexed zero, put $J=e_0e_0^\top$.

\emph{Forward with a specified bit.}

At release prepend a scalar block $e$ to $M$. This keeps an empty first wire in the limit.

For skip leave the table unchanged. For take set $M\gets M+J/e$ and $c\gets ec$. Expanding each minor in the first entry gives the required simultaneous insertion in both masks plus $e$ times the old table. A previous occupation cannot contribute in the limit.

Apply the gates in order. At gain require both first bits and drop them. Multiply $c$ by $M_{00}$ and take the Schur complement of entry zero, by the bordered-minor identity.

\emph{Backward with both bits summed.}

Undo gain by prepending block $1/e$ and multiplying $c$ by $e$. Pull back the gates in reverse order.

Sum skip and take. Put $p=M_{00}$. Multiply $c$ by $1+p$ and use $M'=M-M_{:0}M_{0:}/(1+p)$. For any minor the rank-one expansion, after multiplying by $1+p$, gives its original determinant plus its border with row and column zero prepended. The latter vanishes if either index was already occupied. In an $L D U$ decomposition with unit triangular factors this changes only the first pivot, to $p/(1+p)$.

Undo release by deleting the first row and column, without conditioning.

These operations act linearly on the paired tables, with only nonnegative powers of $e$ at table level. Thus the constant terms implement the specified unregularized operations even on impossible children. In particular a prefix tends to $vv^\top$ for its amplitude vector $v$. Both matrix states are symmetric through these steps. With prefix $(c,P)$ and suffix $(b,G)$ after a proposed child, the mass is the limit of
\[
 cb\det(I+PG).
\]
Indeed the principal-minor expansion and Cauchy--Binet sum all equally sized paired masks. Divide the two masses by their sum or compare by cross multiplication. The limit gives values normalized by the same global gate factors across all leaves.

\smallskip\noindent\emph{Positive computation.}\quad

The minus signs above define identities only. The following evaluator uses nonnegative constants, positive gaps, addition, multiplication and division by positives on weights. Use the lowest exponent and positive leading coefficient of each nonzero quantity in $e$, with a separate structural zero. A sum keeps the smaller exponent and adds coefficients for ties. Products and ratios add and subtract integer exponents. Structural cases depend on the support, independently of the positive gap values. In particular zero parameters in the following words may be exact zeros. A final positive exponent gives zero mass, exponent zero returns the coefficient, and a negative final exponent is an error. This is a formal limit with no small floating parameter.

Write $M=L D V^\top$, using diagonal positive pivots and unit lower factors. Each lower word has rows starting at $r=d-2,\ldots,0$, each row containing $F_r,\ldots,F_{d-2}$ in increasing order, with $F_i(x)=I+xE_{i+1,i}$. Every letter has its own nonnegative parameter. Keep zero letters as padding. Prepending a diagonal block shifts both words and pads the final row with zeros.

\smallskip\noindent\emph{Moving letters.}\quad

Identical neighbors fuse by addition, distant letters commute, and a three-letter braid on adjacent indices replaces parameters $(a,b,c)$ by
\[
 (bc/(a+c),a+c,ba/(a+c))
\]
while changing the index pattern $iji$ to $jij$. If $a=c=0$, use $(b,0,0)$. These identities follow by matrix multiplication.

To prepend $F_i$, commute to the row starting at $i+1$. Braid the incoming letter with the first letters in rows $i+1,i$, commuting past distant letters as needed. The extra letter now has index $i+1$ and continues along the same two rows until it fuses at the row end. To append $F_i$, commute back to the adjacent $i,i+1$ pair in the row starting at zero, braid, and pass the extra $i+1$ into the preceding row. Repeat until fusion at index $d-2$. Both use linear arithmetic.

A prepended upper letter $F_i(t)^\top$ passes through the lower word carrying diagonal $(a,1/a)$ at the two positions, initially $a=1$. On a letter of index $i$ with parameter $x$, set $s=1+tx$, emit $x/(sa^2)$ and update $(a,t)$ to $(as,t/s)$. Neighboring indices get parameter $ax$ and distant ones pass unchanged. These are the two-by-two Gauss identity and diagonal scaling. Only three indices need visiting in each row. On reaching $D$, append the lower letter with parameter $tD_{i+1}/D_i$ to $V$ and apply the carried diagonal to $D$. The append direction matters because the stored word is transposed. Diagonal scalings of one coordinate also affect only adjacent indices. Each gate therefore costs linear arithmetic per side and a site has fewer than $d$ gates.

\smallskip\noindent\emph{First-coordinate operations.}\quad

Split the final row from each lower word. The remaining factors are identity on coordinate zero and triangular words on the tail. The removed rows are unit lower bidiagonals with parameters $l_i,u_i$ respectively. Between the outer factors the matrix is tridiagonal, a lower bidiagonal times $D$ times an upper bidiagonal. A gain eliminates the first pivot, retaining the bidiagonal letters of indices at least one on the tail.

For a first-entry addition of $r$, a current pivot $x$ becomes $p=x+r$. The next lower and upper multipliers are $l_i x/p,u_i x/p$ and the added amount carried to the next pivot is $l_i u_i xr/p$. This follows by eliminating the first column of the tridiagonal core. Use $r=1/e$ for take and retain all pivots. For principal deletion omit the first pivot and start the second with addition $l_0u_0D_0$. Append the surviving bidiagonals to the outer factors in increasing index order. Every such operation costs quadratic work.

For the overlap, form $PG$ by prepending the factors of $P$ to $G$ in reverse multiplication order. Then use
\[
 \det(I+M)=(1+M_{00})\det(I+\operatorname{Schur}_0(M+J)).
\]
Add one at the first pivot as above and discard that pivot after accumulating its factor. Repeat to dimension zero. This works for the nonsymmetric product too. All denominators are positive for $e>0$ because every operation preserves positive pivots, including the scaled insertions.

Each gate takes $O(d_i)$ operations, each first-coordinate operation
$O(d_i^2)$. For a mass evaluation the product uses $O(d_i^2)$ letters
at linear cost each and at most $d_i$ successive quadratic eliminations.
Storing one pair of triangular words and a diagonal per cut gives
the stated space bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reverse}]
Use the backward factors of Lemma~\ref{lem:factors}, with $e>0$ formal and tending to zero. A matrix $M=L D V^\top$ and scalar $c$ encode all equal-cardinality paired masses $c\det M_{S,T}$. A configuration has a common central subset $K$ of occupied slots weighted by $\prod_{j\in K}D_j$. Two arms travel from $K$ through lower bidiagonal words $L,V$ to masks $S,T$. The letters act from right to left. A lower shear $F_i(x)=I+xE_{i+1,i}$ allows any mask to stay with weight one or an occupied $i$ to move into a vacant $i+1$ with weight $x$. Upper shears reverse direction. Diagonals only weight occupancies. The resulting path sum is exactly the minor by Cauchy--Binet. No sign comes from adjacent motion. The left and right arms represent both copies of the positive network.

\emph{Reconstruction rule.} Suppose a local replacement preserves the partition sum for each pair of external masks, including any recorded scalar multiplier. Given a sampled new configuration, retain everything outside the patch and redraw the old interior proportional to its old weights conditional on those masks. This recovers the old joint law. Indeed summing the new interior gives the exact normalization of the conditional draw. The same argument applies to a patch containing an output bit as a hidden choice. Iterate in reverse order starting with the unique path on zero wires. This is a Gibbs reconstruction of the removed variables, independent of how many configurations were merged.

The algorithm keeps the lowest exponent and positive leading coefficient of each nonzero rational weight. Every conditional choice keeps just options attaining the minimum exponent, in proportion to their coefficients. At each fixed input size there are finitely many histories. Hence taking limits of the finite products and sums of these conditional probabilities gives the limiting law. There is no conditioning on an unreachable endpoint in a sampled history, since every step selected with positive limiting probability also has positive probability for small positive $e$. Exact zero shear weights are omitted as moves.

\smallskip\noindent\emph{How to reverse the recorded operations.}\quad

During preparation use the suffix recurrence with skip and take
multipliers $u,v$ respectively, each one for an allowed choice and
$e$ otherwise. The bordered-minor expansion now gives scalar
multiplier $u+vp$ and first pivot $up/(u+vp)$, leaving both triangular
words unchanged. The triangular word has rows $r=d-2,\ldots,0$ with letters $r,\ldots,d-2$ in that order. Each letter stores its input and output occupancies on its own two slots during sampling. Full masks at the two exits and at the center suffice for the remaining operations.

\emph{Gates.} Record braid, fusion and upper/lower interchange operations as they are applied by the earlier factor algorithm. For each patch the stored new local records determine the assignments on the first and last occurrences of each affected slot. Enumerate at most eight old paths by stay/move on at most three letters, retaining only the requested endpoints. All have computable product weights. In a Gauss interchange the carried diagonal acts after the old shear pair and its weight is fixed by the patch output mask. The new diagonal acts between the new upper and lower letters and its weight can depend on the intermediate mask. It need not be used to resample the old interior. In detail, with $A$ the carried diagonal, the identity is $A U_i(t) F_h(x)=F_h(x') A' U_i(t')$. The reconstructed old paths use just $U_i(t) F_h(x)$ because $A$ is constant given the output. The new internal diagonal affects the law of the sampled new path but never changes an occupancy. Neighboring indices are included even when the shears commute algebraically. Only disjoint letters can be silently interchanged. The zero-sum braid convention is the one in Lemma~\ref{lem:factors}.

\emph{Crossing the center.} Reversing an upper letter moved across $D$ requires transposing the recovered rightmost lower letter of the opposite arm, exchanging its input and output and updating the central subset accordingly. Diagonal conjugation rescales weights without changing path choices. When a gate emerges at an outer end, remove it and update that arm's exit to its input. These actions implement the two sides of the paired transition.

\emph{Undo a principal deletion.} The exterior masks get an empty slot zero. First undo the insertions of the new bidiagonal rows, keeping their individual transitions. These recover the two masks at the inner ends of the unchanged outer factors. Restore slot zero empty on these masks too, since the outer factors act only on the tail. Call the resulting masks $y^0,y^1$. Resample the original central diagonal and both old bidiagonals conditional on those masks as described below. This is the reconstruction rule for the tridiagonal refactorization above.

\emph{Emit the site bit.} The old first pivot is $x$. Let $u,v$ respectively weight skip and take. Both are one except that a disallowed choice has weight $e$. Preparation multiplies the common scalar by $z=u+vx$ and changes the first pivot to $ux/z$. If the new central slot zero is occupied, emit skip. Its weight including the scalar is $ux$. Otherwise choose skip or take with weights $u,vx$. For take, occupy slot zero all the way along both arms. This is possible because the lower words cannot move into zero, so in the previously empty case both exits are empty there. Conversely if both old exits are occupied at zero then both arms must have retained a central zero-slot particle throughout. Erasing these two straight paths gives exactly one empty-center configuration. This bijection proves the split, including cross terms. Slot zero is touched only by the single letter of index zero on each arm.

\emph{Undo an added gain axis.} The backward insertion has pivot $1/e$ and scalar $e$ and is decoupled from the remaining slots. Thus the occupied case has unit weight and the empty case weight $e$. Discard the extra occupied slot, removing the padding letters. Its occupancy in a feasible limiting sample follows from the argument below.

\smallskip\noindent\emph{Linear reconstruction of the tridiagonal core.}\quad

For arm $b$ the bidiagonal has unit diagonal and subdiagonal $l_i^b$. Its elementary letters act in decreasing index order. Scan coordinates from low to high for the conditional calculation. A state is a pair $p_b$ of carry bits giving whether an earlier particle moves from $i-1$ to $i$ on each arm. For a central bit $k$ shared across arms define
\[
 q_b=p_b+k-y_i^b .
\]
Require $p_b\le y_i^b$, $q_b\in\{0,1\}$ and zero initial and terminal carries. These conditions say that the central particle either stays or moves right and an incoming particle must end here. The weight is
\[
 D_i^k\prod_{b:q_b=1}l_i^b.
\]
A four-state forward sum followed by reverse conditional draws therefore suffices. Each valid history gives unique letter records. Just before the letter moving $i$ to $i+1$, slot $i$ contains $k$ and slot $i+1$ contains $y_{i+1}^b-q_b$, since higher letters acted first. This also covers a one-slot core with no letters.

\smallskip\noindent\emph{Correctness at the endpoints and cost.}\quad

Before any rewrites the only perturbations are the factor $e$ for an empty gain axis and for a disallowed bit. All other forward network weights are independent of $e$. In particular the apparent inverse power on a gain cancels with its scalar. The empty-to-empty partition sum has constant term exactly the total allowed squared weight in normalized gate units. If the constant vanishes reject. Otherwise each defect has vanishing probability, so reconstructed samples obey every gain and pin. The observed word law follows by summing the two independent path copies for a fixed word. No division by the probability of a particular hidden path is required.

There are fewer than $d_i$ adjacent gates at site $i$. Each arm update touches $O(d_i)$ letters, recording bounded-size patches. A principal deletion takes $O(d_i)$ insertions of at most $O(d_i)$ patches each. Whole-word relabeling costs $O(d_i^2)$, and each tridiagonal reconstruction costs $O(d_i)$. Each reverse patch has bounded size and branching. Thus compilation and sampling each take $O(\sum_i d_i^2)$ arithmetic, including the records for the backward sweep. The current unrolled record has that same storage bound, with $O(\max_i d_i^2)$ auxiliary working slots. Direct gap sums remain separate.

These bounds count leading-term field operations and categorical choices, not rational bit lengths, integer ticket construction, random bits or data movement. Exact random sampling assumes independent uniform integer draws from the requested ranges. The leading-term rule and product sums on weights are subtraction-free, with exponent arithmetic, occupancy logic and sampling comparisons separate. There is no floating-point certification claim.
\end{proof}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The
author designed and directed the research program. \par
The computer checks of Section~\ref{sec:identity}, the numerical values and
simulations of Sections~\ref{sec:permuton}--\ref{sec:clean}, the finite checks
of the constructions in Sections~\ref{sec:transfer} and~\ref{sec:positive},
and the timing comparison enter no proof. None of the results is formalized. \par
The decision to circulate this note, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this note should
be treated as established until that review has occurred.

\end{document}